\documentclass[11pt]{amsart}
\usepackage{amssymb,amscd,mathtools}
\usepackage[letterpaper,textwidth=6in,textheight=8.8in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Sutured Floer homology and cobordisms]{A natural isomorphism \(SHM \cong SFH\) over \(\mathbb Z/2\mathbb Z\)}
\author{Phunsukh Wangdu}
\address{Imperial College of Engineering\\Delhi, India}
\email{Phunsukh\_Wangdu@outlook.com}
\begin{document}
\raggedbottom
\begin{abstract}
Juh\'asz introduced the balanced sutured cobordism category, in
which a cobordism carries a contact structure on its vertical
boundary. Using Heegaard Floer homology, he constructed a functor
from this category to finite-dimensional vector spaces over
$\mathbb F_2=\mathbb Z/2\mathbb Z$. Kronheimer and Mrowka introduced
sutured monopole homology and proved its invariance over $\mathbb Z$.
Sivek verified that their argument extends to $\mathbb F_2$, and
Li constructed monopole cobordism maps with local coefficients.
We prove that Juh\'asz's functor is naturally isomorphic to an
untwisted $\mathbb F_2$-version of Li's cobordism functor. A single
isomorphism at each object intertwines the total maps of all
balanced sutured cobordisms.
\end{abstract}
\maketitle

\noindent{\bf Author Declaration}.
The author claims no personal credit for this work. Full recognition is due to the mathematicians whose contributions laid the foundations for this work and made it possible. Those who undertake the demanding task of verifying, interpreting, and advancing the mathematical community’s understanding of this proof deserve full credit for their efforts.

All of the work, except for this declaration, was generated by AI. The author did not contribute more than 20$\%$ of weekly limit of a ChatGPT \$200 subscription, and sending several prompts for the Codex agent to achieve the final goal. The final goal is manually decomposed into several steps:
\begin{itemize}
	\item Build a monopole differential d with monopole link surgery cube that computes $SHM$, and compare with the HF differential.
	\item Compare the 2-handle cobordism between rational homology 3-spheres.
	\item Compare general cobordism between closed oriented 3-manifolds.
	\item Compare balanced sutured cobordisms between balanced sutured manifolds.
\end{itemize}

The author did not check how the agent achieved each step and what techniques were used. The author did not even check if each of the above steps is essential or even present in the final version of this work. The author only knew that each step was claimed to be achieved by the agent, and the final work was assembled.
\section{Introduction}

Suppose that two cobordisms have a common end. An isomorphism
between the two Floer groups of that end is useful for comparing
the composite only if it works for both cobordisms. The same
constraint arises for all diffeomorphisms and all self-cobordisms
of a fixed sutured manifold. We prove that these constraints can
be satisfied simultaneously.

We use Juh\'asz's category $\mathbf{BSut}$
\cite[Definitions 2.3--2.4, 2.7 and 2.12--2.14]{Juhasz}.
A balanced sutured manifold $X=(M,\gamma)$ has no closed components,
every boundary component meets the sutures, and the signed regions
satisfy $\chi(R_+(\gamma))=\chi(R_-(\gamma))$. A morphism
$\mathcal W:X_0\to X_1$ is represented by $(W,Z,[\xi])$ with
\[
                 \partial W=-M_0\cup Z\cup M_1 .
\]
Here $\xi$ is a positive contact structure on the vertical part
$Z$, with convex boundary and the prescribed dividing sets. We use
deformations through such structures and orientation-preserving
diffeomorphisms relative to the parametrized ends. Write
\[
 H(X)=\mathit{SFH}(X;\mathbb F_2),\qquad
 M(X)=\mathit{SHM}(X;\mathbb F_2).
\]
The first functor is that of \cite[Theorem 11.11]{Juhasz}. The
second uses untwisted closure groups and the geometric operations
of Section~\ref{sec:binary}.

\begin{theorem}\label{thm:main}
There is a natural isomorphism $\Phi:H\Rightarrow M$. More
explicitly, there are isomorphisms $\Phi_X:H(X)\to M(X)$ over
$\mathbb F_2$ such that for every balanced sutured cobordism
$\mathcal W:X_0\to X_1$ one has
\[
            \Phi_{X_1}H(\mathcal W)=M(\mathcal W)\Phi_{X_0}.
\]
\end{theorem}

The maps are total maps on homology. We allow disconnected objects
and traces, the empty object, and components of $Z$ disjoint from the
outgoing end. There is no restriction on second homology. As usual
in the handle description, each four-dimensional component has
boundary. Remark~\ref{rem:closed} gives the extension if wholly
closed components are admitted. The assertion is existence. We make
no claim of uniqueness, monoidality, a chain-level natural
transformation, or a comparison for individual
$\operatorname{Spin}^c$ structures.

\subsection{Previous comparisons and the coefficient question}

For closed three-manifolds, embedded contact homology (ECH) enters
the comparison of Heegaard Floer and monopole Floer homology in
two ways. Taubes \cite[I, Theorem~1]{Taubes}
identified the ECH of a closed contact three-manifold $Y$ with
the monopole Floer cohomology of $Y$. Kutluhan, Lee and Taubes
\cite[I, Main Theorem]{KLT} used a version of ECH for a stable
Hamiltonian structure on an auxiliary connected sum to identify
the long exact sequences of Heegaard Floer and monopole Floer
homology. Independently, Colin, Ghiggini and Honda used open book
decompositions to compare the hat versions of Heegaard Floer
homology and ECH \cite{CGHopen,CGHhat}. They then proved a
$U$-equivariant isomorphism
$HF^+(-Y;\mathbb F_2)\cong\mathit{ECH}(Y;\mathbb F_2)$
\cite[Theorem~1.0.1]{CGHplus}. Combined with Taubes's theorem,
this gives a second proof of the comparison for $HF^+$ over
$\mathbb F_2$.

Juh\'asz defined sutured Floer homology by a Heegaard diagram
\cite{Jdiscs}. Kronheimer and Mrowka defined the monopole invariant
using an extremal summand of the Floer homology of a closure
\cite[Theorem 4.4]{KMexc}. Lekili's closure formula
\cite[Theorem 24]{Lekili} recovers sutured Heegaard Floer homology
from an extremal $HF^+$ group. Baldwin and Sivek
\cite[Theorem 1.3]{BSeq} gave a comparison over a Novikov field
carrying the Heegaard contact invariant of a sutured contact
manifold to its monopole contact invariant. Colin, Ghiggini and
Honda \cite[Theorems~1.3 and~1.6]{CGHsut} used contact closures
to identify the sutured ECH of $(M,\gamma,\xi)$ with both
$\mathit{SFH}(-M,-\gamma)$ and $\mathit{SHM}(-M,-\gamma)$ over
$\mathbb F_2$. The question here is whether one can choose the
isomorphisms between the two sutured Floer groups compatibly with
every cobordism, including every automorphism of an end.

There is a coefficient issue even before comparing the maps.
Sivek's argument \cite[\S2.2]{Sivek} for the invariance of the
groups over $\mathbb F_2$ predates Li's construction of cobordism
maps with local coefficients \cite[Theorem 1.2]{Li}. Baldwin and
Sivek's untwisted naturality theorem fixes the closure genus
\cite[Corollary 1.12]{BS}. Moreover, the contact gluing argument
involves excision along tori \cite[Proposition 3.22]{Li}.
We use the twisted theory to compare finite collections of
geometric binary maps. Entrywise squaring removes all the
projective scalars at once. This gives simultaneous changes of
genus over the ground field without evaluating a Novikov series
at one.

\subsection{From a generator bound to a spectral sequence}

Our approach to the cobordism maps grew out of work on sutured
instanton homology. From a doubly pointed Heegaard diagram of a
knot $K$ in a rational homology sphere $Y$, Li and Ye
\cite[Theorems~1.2 and~1.6]{LYdiagrams} constructed a sutured
handlebody. They bounded the dimension of instanton knot homology
$\mathit{KHI}(Y,K)$ by that of the sutured instanton homology of
this handlebody. For $(1,1)$-knots in lens spaces they obtained
\[
 \dim_{\mathbb C}\mathit{KHI}(Y,K)
 \leq \operatorname{rank}_{\mathbb Z}\widehat{\mathit{HFK}}(Y,K;\mathbb Z).
\]

The key step was a drilling inequality \cite[Proposition~3.14]{LYdiagrams}.
In a balanced sutured manifold $(M,\gamma)$, drill out disjoint
arcs from $R_+(\gamma)$ to $R_-(\gamma)$ and add a meridional
suture for each arc. If each arc represents zero in
$H_1(M,\partial M;\mathbb Q)$, the dimension of sutured instanton
homology cannot decrease. Baldwin, Li and Ye
\cite[Theorems~1.1 and~1.9, Proposition~3.1]{BLY} showed that
it suffices for the sum of the strand classes to vanish. This
allowed them to drill a tangle meeting every interior region of
an admissible sutured Heegaard diagram $\mathcal H$ for
$(M,\gamma)$. They decomposed the sutured instanton homology of
the drilled manifold into one-dimensional summands indexed by the
Heegaard generators. Thus
\[
 \dim_{\mathbb C}\mathit{SHI}(M,\gamma)
 \leq \dim_{\mathbb C}\mathit{SFC}(\mathcal H;\mathbb C).
\]
Here $\mathit{SFC}$ is the sutured Heegaard Floer chain complex,
so the right side counts generators before taking homology.
Baldwin, Li and Ye \cite[\S4]{BLY} outlined how to use two bypass maps to
obtain a spectral sequence starting with these generators. They
proposed comparing the resulting differential with the Heegaard
differential.

For $H_2(M;\mathbb Z)=0$, Baldwin, Li, Sivek and Ye
\cite[Theorem~1.2]{BLSY} constructed a differential on
$\mathit{SFC}(\mathcal H;\mathbb C)$ whose homology is
$\mathit{SHI}(M,\gamma)$. On a nice diagram its component of
Maslov degree $-1$ has the same support as the Heegaard
differential. For grid diagrams of a knot $K\subset S^3$, they
also resolved the ambiguity in the coefficients by means of sign
assignments. The Maslov filtration then gives a spectral sequence
\cite[Theorems~1.4 and~1.6]{BLSY}
\[
 \widehat{\mathit{HFK}}(S^3,K;\mathbb C)\otimes W^{\otimes n}
 \Longrightarrow
 \mathit{KHI}(S^3,K;\mathbb C)\otimes W^{\otimes n}
\]
for every sufficiently large $n$, where $W$ is a two-dimensional
complex vector space. Comparing total dimensions and cancelling
the common factor $2^n$ gives the rank inequality of Li and Ye
for every knot in $S^3$.

\subsection{How to compare the maps}

The basic operation is a contact two-handle attachment. On an
adapted Heegaard diagram it appends a specified crossing to each
state. On a closure it is a surgery followed by a product
identification. To relate these descriptions we drill strands
through the regions of a Heegaard diagram. Following Baldwin, Li,
Sivek and Ye \cite{BLSY}, we use the disks of the drill to distinguish
the states and two bypasses at each strand to recover a differential.

We adapt Hui Jia's construction of a common closure for the two
bypasses \cite[\S\S 8.2--8.5]{Jia} to monopole Floer homology.
To compute the coefficient of an empty bigon or rectangle, we
also follow Jia \cite[\S 9]{Jia} and fill only the strands inside
the polygon. Cutting the resulting manifold along disks gives a
dimension count that forces the coefficient to be nonzero, hence
equal to one over $\mathbb F_2$. We still have to rule out higher
terms, both in the monopole differential and in the map for the
handle attachment.

We record a multiplicity at every strand. Long collars at marked
sections allow us to lift the relative index calculation to these
multiplicities. An empty bigon or rectangle changes degree by one.
Every positive domain factors into such moves, and we choose the
period larger than the number of states. This determines the full
differential. On a compression map the degree change is zero, so
the same argument excludes every positive correction once we know
the map on the drill.

For several attaching circles at one end we put all their strands
in a single diagram. To examine one attachment we first fill the
strands belonging to the others. The order of these fillings must
give the same comparison on homology. We prove this by comparing
the actual projections after surgery, including the homotopies
used to remove the remaining auxiliary diffeomorphisms. The
result is a simultaneous comparison for each finite collection of
compressions and their turns. Compactness over the finite field then
gives one family for all of them.

Section~\ref{sec:binary} shows how to make the untwisted monopole
maps compatible across closure genera.
Section~\ref{sec:diagrams} gives the marked Heegaard transitions.
Sections~\ref{sec:drill} and~\ref{sec:transfer} construct the
monopole complex and calculate the differential on its state
lines. The calculation uses the geometric filling equivalence
proved independently in Section~\ref{sec:marked}.
Section~\ref{sec:comparison} compares a finite family of
compressions. Section~\ref{sec:handles} proves
Theorem~\ref{thm:main} by recovering the other handles from
these maps and their turns.

\clearpage
{\small\tableofcontents}
\clearpage
\section{The monopole maps over the field of two elements}\label{sec:binary}

There are two choices to reconcile in defining a cobordism map. Even
for a single contact handle it is convenient to choose closures at its
two ends together. A second handle can require a different choice at
the common end. Moreover the genus needed for all the handles in a
presentation can exceed the genus used to define either end group.
We first make compatible choices for the monopole theory alone.

\subsection{Closures and elementary operations}

Write $k=\mathbb{F}_2$. If $X=(M,\gamma)$ is nonempty, attach $F\times[-1,1]$
along an annular neighborhood of the sutures, with $F$ connected of
positive genus and one boundary circle for each suture. Each component
of $R_\pm(\gamma)$ meets a suture. Consequently each of the two
resulting surfaces is connected, and their Euler characteristics
agree by balance. Identify them by a diffeomorphism and retain the
marking of $M$ and a product neighborhood of the identified surface
$R$ in the closed manifold $Y$. Put $g=g(R)\geq 2$. In this closure
the group we use is
\[
 V_g(X)=\bigoplus_{\langle c_1(\mathfrak s),[R]\rangle=2g-2}
           \widetilde{HM}_\bullet(Y,\mathfrak s;k).
\]
All the structures in the sum are nontorsion. Here and below we use
the extremal group of Kronheimer and Mrowka
\cite[\S\S2--4]{KMexc}, with the field convention of
Sivek \cite[\S2.2]{Sivek}. In particular the product group for
$R\times S^1$ is a line. The group $V_g$ is finite dimensional.
We use the fixed-genus maps of Baldwin and Sivek
\cite[Theorems 7.2 and 7.5]{BS}, choosing one representative at each
admissible genus. The construction by auxiliary twists works over $k$
as explained below. The only scalar ambiguity over $k$ is trivial.

Call a cobordism special if its vertical boundary is an invariant
product with the prescribed end identifications. For now every
four-dimensional component has boundary and the ends are nonempty.
Write $C_i$ for a contact handle attachment in the orientation of the
gluing map. Thus a contact structure on a complement in $-M'$ gives
a map from the group of $M$ to that of $M'$. We use the following
geometric maps at a common genus \cite[\S\S3--5]{Li}.
\begin{enumerate}
\item A diffeomorphism changes the marking. For a special cobordism
adjoin the auxiliary product to the entire trace and use the sum of the
closed monopole cobordism maps between extremal groups. The sections
at successive cuts are homologous by the product. In the composition
law every contributing intermediate restriction has the prescribed
Chern evaluation.
\item For $C_0$ (adjoining a standard ball) and $C_1$ (attaching a
product band) use the identity of a common closure. Starting with an
auxiliary surface for the enlarged manifold, absorb the disk or the
band into the auxiliary surface for the smaller one. We take the
surface on the enlarged side connected, with genus to spare.
\item For $C_2$, push the attaching circle into the interior, perform
surgery with the boundary framing, and undo the extra product band.
The annulus swept out in pushing the circle in, capped with a meridian
disk of the surgery solid torus, is the product disk for that band.
For $C_3$ use the interior three-handle on a parallel sphere and undo
the addition of the resulting standard ball. In turning a compression
around we use the reversed trace with the dual knot, retaining the
band identification \cite[\S5.2]{Li}.
\end{enumerate}
We retain the parametrizations in the absorption and cancellation
maps. Adding genus to the connected exterior of the prescribed
patches makes any finite collection of these choices possible at one
genus. None of these prescriptions uses a Heegaard Floer map.

\subsection{Comparison with local coefficients}

Let $\Lambda$ be the Novikov field over $k$, with real exponents
and only finitely many terms below any given bound. Write $U(X)$
for a representative of the twisted system over $\Lambda$ and
$U(e)$ for a representative of an elementary map. Write $\doteq$
for equality up to a nonzero scalar.

\begin{lemma}\label{lem:merge}
There are isomorphisms $A_{X,g}:V_g(X)\otimes_k\Lambda\to U(X)$
such that for every elementary realization $D_{e,g}$ of $e:X\to Y$
at genus $g$,
\[
 A_{Y,g}(D_{e,g}\otimes 1)\doteq U(e)A_{X,g}.
\]
The same assertion holds for a word in these operations at a common
genus.
\end{lemma}

\begin{proof}
On a marked closure choose a nonseparating curve $\eta$ in $R$.
Merge the closure with $(R\times S^1,\eta)$ along the two copies
of $R$, inserting a generator of the twisted product line. Follow
the merge by the twisted change to the reference closure. The
excision isomorphism and compatibility with changes at the same
genus are the merge calculation of Baldwin and Sivek
\cite[Theorem 7.7 and Proposition 7.8]{BS}. We spell out the
coefficient issue. Form the complexes over $k$ from the outset.
The K\"unneth maps for the separated pieces are isomorphisms
over a field. In the local system the element $t-t^{-1}$ is
invertible. These are the two coefficient checks in the excision
and product computations \cite[Theorems 3.1--3.3 and Corollary 3.4]{KMexc};
see \cite[\S2.2]{Sivek} and \cite[Remark 2.19]{BScontact}.
The two decompositions of the merge with an auxiliary twist trace
in \cite[proof of Proposition 7.8]{BS} therefore give the same
projective map, including for inverses of twist isomorphisms.
In particular the same-genus changes computed over $k$ are
invertible and transitive, since after extension they are so up to a
scalar and proportional binary isomorphisms are equal. This argument
does not commute reduction modulo two with taking integral homology.

For a handle in the interior, merging before or after the handle
gives the same trace relative to the ends. The local system uses the
same cylinder on $\eta$ at the saddle, and the sections through the
saddle enforce the same extremal restrictions. The auxiliary twists
also miss the handle. For the twisted change of genus use the
cut-ready closure of \cite[\S5]{BS}. Reserve a genus-one subsurface
with two boundary circles in the larger auxiliary surface, with
connected complement. Identify the circles on the complement to
recover the smaller surface. Choose the gluing to match the collars
of the circles, and the two portions of the marking to run between
them. The two cutting tori and the insertion of the mapping-torus
generator then lie off the interior handle. Both orders carry
the same local system chain. Other choices are related to these by
same-genus changes. This proves the compatibility used in
\cite[Proposition 3.2]{Li}.

For a common-closure identity use the same merge on both sides.
Make the genus change away from the absorbed disk or band. The
larger auxiliary surface on the enlarged side has genus at least
two, so the subsurface just used is available there. The descriptions
by surgery and splitting now prove the equations for $C_2,C_3$
and the turned operation. Transport of all data gives the equation
for diffeomorphisms. Composition proves the last assertion.
\end{proof}

If two binary matrices become proportional over $\Lambda$, they
are either both zero or have a corresponding pair of entries equal
to one, forcing equality. Thus every projective relation between
words at a single common genus holds exactly. We use the contact
cell decomposition, cancellation, product and composition results
of \cite[\S\S3--4 and Propositions 5.4--5.5]{Li} on admissible
intermediate manifolds. In particular the torus excision in
\cite[Proposition 3.22]{Li} takes place in the twisted theory.
The need for that step is pointed out in \cite[Remark 1.19]{LYenh}.
For a general change of genus the two sides of a comparison are
written in different coordinates, so the argument about binary
entries alone no longer suffices.

\subsection{Simultaneous descent}

\begin{lemma}\label{lem:descent}
Let $D,E$ be representations of a finite directed graph in
finite-dimensional $k$-vector spaces. Suppose that over an extension
field of $k$ there are invertible matrices $P_x$ at the vertices and
nonzero scalars $c_e$ on the edges such that
\[
                 P_yD_e=c_e E_eP_x\qquad(e:x\to y).
\]
Then $D$ and $E$ are isomorphic over $k$.
\end{lemma}

\begin{proof}
Write $P^{[2]}$ for entrywise squaring. Since the arrows are binary,
$P_y^{[2]}D_e=c_e^2 E_eP_x^{[2]}$. Hence the matrices
\[
                  Q_x=P_x(P_x^{[2]})^{-1}P_x
\]
satisfy $Q_yD_e=E_eQ_x$. The three scalar factors in this
calculation are $c_e,c_e^{-2},c_e$, even for a loop.

The exact intertwining equations are linear over $k$. On their
solution space the product of the vertex determinants is a nonzero
polynomial, as witnessed by $Q$. It is nonzero at some point over
the infinite field $\bar k$, hence at a point defined over one
finite extension of degree $n$. Restricting scalars gives
$D^{\oplus n}\cong E^{\oplus n}$. Both representations are modules
of finite length over the image of the path algebra on $D\oplus E$.
Comparing multiplicities in the Krull--Schmidt decompositions gives
$D\cong E$. The empty determinant is one, so zero spaces cause no
exception.
\end{proof}

\begin{proposition}\label{prop:genus}
There are binary isomorphisms $T^X_{hg}:V_g(X)\to V_h(X)$ with
$T^X_{gg}=1$, $T^X_{ih}T^X_{hg}=T^X_{ig}$ and
\[
                  T^Y_{hg}D_{e,g}=D_{e,h}T^X_{hg}
\]
for every word admitting both realizations.
\end{proposition}

\begin{proof}
Take a small skeleton. Equal dimensions follow from
Lemma~\ref{lem:merge}. For each triple $(X,h,g)$ the possible
isomorphisms form a nonempty finite discrete space. Each equation
specifies a closed subset of the product. For finitely many equations
choose a genus $G$ supporting all the presentations occurring in
them. For each $g$ compare the entire graph used there with its
realization at $G$. The matrices $A_{X,G}^{-1}A_{X,g}$ satisfy
the hypotheses of Lemma~\ref{lem:descent}, with the same matrix
at every occurrence of $X$. Obtain binary intertwiners $B_{X,g}$
into genus $G$. Then $T^X_{hg}=B_{X,h}^{-1}B_{X,g}$ solves these
equations, including transitivity. Compactness gives all the
isomorphisms at once.
\end{proof}

Fix a reference genus at each nonempty object and denote the resulting
group by $M(X)$. Transport each elementary map to the reference groups
using Proposition~\ref{prop:genus}. Any composite may now be computed
at one large genus. This recovers each given binary realization in
its own genus coordinates. Two choices of transports give isomorphic
systems. Indeed, for any finite list of arrows use a common large genus
to compare the two choices and then apply the same compactness argument
to the object isomorphisms.

\subsection{Isolated components and empty ends}\label{sec:balls}

Let $\mathcal W=(W,Z,[\xi]):X\to Y$. For now suppose that each
component of $W$ has boundary. Following
\cite[Definition 10.1]{Juhasz}, move a small standard contact ball
from each component of $Z$ missing $Y$ to the outgoing end. Write
$Z'$ for what remains, $Y'$ for the enlarged end and $j:Y\to Y'$
for ball addition. This includes the case of a closed contact
component of $Z$. Every component of
$N=X\cup_{\partial X}(-Z')$ meets the outgoing boundary, so none is
closed. The convex boundary Euler class identity
\cite[Lemma 2.6]{Juhasz} gives balance. Write $G$ for gluing with
$-\xi|_{Z'}$ and $S:N\to Y'$ for the remaining special trace. Define
\begin{equation}\label{eq:balls}
                     M(\mathcal W)=M(j)^{-1}M(S)M(G).
\end{equation}

We verify that removing a further ball does not change this answer.
After the first removals write $N^\circ$ for $N$ punctured at the
extra ball, $T:N^\circ\to N\sqcup B$ for the three-handle on its
parallel sphere, and $j_N$ for ball addition. The contact handle
filling the puncture has map $M(j_N)^{-1}M(T)$. The special trace
after the extra removal is $(S\sqcup\mathrm{id}_B)T$, by the collar
identification in \cite[proof of Proposition 6.5]{JZ}. Common
closures give
\[
 M(S\sqcup\mathrm{id}_B)M(j_N)=M(j_{Y'})M(S).
\]
Gluing the filling contact handle last therefore cancels the extra
ball in \eqref{eq:balls}. This also proves agreement with direct
gluing whenever the unpunctured intermediate manifold is admissible.
Compare two systems of balls by removing both, first passing through
a third disjoint system if necessary. The argument never fills the
last boundary sphere of a closed component.

In composing, carry the first outgoing balls through the next trace
as product balls and remove the balls required by the second vertical
piece. Every component of the combined vertical piece now meets the
final enlarged end. Move the first interior handles past the second
boundary handles by disjointness and compose the gluing maps and the
special maps separately. The preceding cancellation removes any
surplus balls. This proves the composition law, with the invariant
collar giving the identity.

Set $M(\varnothing)=k$. For an empty end carry one extra standard
ball through the entire construction and identify $k$ with its group
by the unique nonzero vector. On a nonempty end use the ball addition
isomorphism. Adding two such balls gives the same identification,
since their additions commute with the elementary operations and
their interchange acts trivially on the two-ball line. Thus the same
extra ball may be used throughout any composition, even at an empty
cut. Thus the untwisted monopole maps define a functor independently
of the comparison with Heegaard Floer homology.
\section{Keeping the marked multiplicities}\label{sec:diagrams}

For the next several sections $X$ is nonempty with connected boundary.
Our immediate aim is to compare a finite collection of contact
two-handles and their turns. A diagram adapted to one attaching circle
need not display a second attaching circle conveniently. We will use
one diagram at the common end, with a separate set of marked points
for each occurrence of the end. To pass between the two presentations
we need to remember the multiplicity at \emph{each} marked point,
including when the meridians of the corresponding strands are dependent.

\subsection{Diagrams for a compression}\label{sec:adapted}

Use balanced Heegaard diagrams $(\Sigma,\boldsymbol\alpha,
\boldsymbol\beta)$ of degree greater than one. A state chooses one
crossing on each circle of each family. A domain is an integral
combination of the complementary regions, zero on regions meeting
$\partial\Sigma$, with boundary on the attaching curves. For a domain
from $x$ to $y$ we take the boundary along the first family to run
from $x$ to $y$. A periodic domain has boundary a sum of whole
circles. Admissibility means that every nonzero periodic domain has
both signs. In a nice diagram every interior region is a bigon or
a square. We use \cite[\S\S2--4]{Jdiscs} and
\cite[Theorem 6.4, Proposition 7.3 and Theorem 7.4]{Jnice}.
In particular the Maslov index is the Euler measure plus the two
point measures, and each empty embedded bigon or rectangle contributes
one in the direction given by its boundary. Here emptiness excludes
state points in the interior.

A mark in the complement of the curves determines a vertical strand
in the product before compression of the Heegaard surface. For a
list $P$ of marks, delete open disks there. This gives a diagram for
the complement $X_P$ of the corresponding open strand neighborhoods,
with meridional sutures. A list is \emph{full} if it meets every
interior region. In that case the drilled differential vanishes, since
a disk has zero multiplicity on every region meeting the boundary.
We use integral homology for the topology of drills.

We call attachment of a contact two-handle along a curve meeting
the dividing set transversely twice a \emph{compression}. We use
the conventions of \cite[\S3, Lemma 3.13 and \S6]{JZ}. For a
compression $E\to B$ take an admissible diagram $\mathcal H$ for
$E$. Add a boundary band and close two arcs through it, each
disjoint from the old circles of its own family. Denote the resulting
diagram by $\mathcal H'$ and the crossing in the band by $c$.
In gluing orientation the map sends $x$ to $xc=x\cup\{c\}$. In
the diagram with the families exchanged, the turn sends $xc$ to
$x$ and every other state to zero.

\begin{lemma}\label{lem:band}
The pair can be chosen with $\mathcal H'$ nice. If $\mathcal H$
has $s$ states, at least $2s$ states of $\mathcal H'$ omit $c$.
There is one list $P$ full on both diagrams, with strands and
boundary return arcs disjoint from the handle.
\end{lemma}
\begin{proof}
Two opposite sectors at $c$ meet the long sides of the band. A
periodic domain has coefficients $0,m,0,-m$ there, in cyclic
order. Nonnegativity forces both jumps to vanish. The jumps are
constant along the two new circles, so this leaves a periodic domain
on $\mathcal H$. Conversely an old periodic domain extends by zero
on the band. Thus admissibility is equivalent in the two diagrams.

Apply the algorithm of \cite[Theorem 6.4 and Lemma 6.6]{Jnice}
with empty decomposing subsurface. To keep the band fixed, truncate
the two triangular corners towards its feet. Each incident edge
retains a segment in the old surface and the truncation preserves
the topology of the region. The cuts of nonsimply connected regions
and the tracks through bad regions and intervening squares may
therefore be drawn on the old surface, crossing the final edge on
such a segment. In the returning case the circle slid over has a
whole bank adjoining the returning squares and the bad region.
Both banks of either added circle meet the exterior at $c$, ruling
out these circles. Sliding a new arc over an old circle of the same
family is allowed, since it becomes an isotopy after compression
along the old disks. Thus the contact presentation persists.

Make a short finger move between the two new arcs just beyond one
foot. This replaces a corner by a corner and two consecutive bigons,
with the lateral regions still exterior. It leaves the old diagram
unchanged. Each old state extends using either new crossing instead
of $c$. Mark every interior tile of $\mathcal H'$ once outside the
band. Subdividing an old interior region cannot give it access to the
boundary, so the marks are full on $\mathcal H$ as well. In each
signed region cut along the corresponding attaching arc. Even for
a separating arc every resulting piece meets an old suture interval.
Join each endpoint disk to such an interval by a slit. A slit from
a new hole to the old boundary leaves the piece connected, so the
slits can be chosen successively disjoint. These are the return
arcs used below.
\end{proof}

\subsection{A single diagram at a repeated end}

\begin{lemma}\label{lem:common}
For finitely many occurrences of $X$ as an end in
Lemma~\ref{lem:band}, or in an identification, there is an
admissible nice diagram $J$ of $X$ with one mark in every interior
tile and no other marks. Its list $D$ contains disjoint sublists $P$
displaying the prescribed tangles, up to the parametrized isotopies
of the respective occurrences.
\end{lemma}
\begin{proof}
For an identification take a fully marked nice diagram and its image.
Use a separate copy of the strands at each occurrence. Move their
endpoints along the returns towards separate suture intervals, and
make the interiors disjoint by general position. This isotopes each
decorated tangle separately. Transport the parametrization for that
occurrence along the isotopy. Only its own handle must miss the
tangle.

Take a balanced diagram of the joint drill and cap the distinguished
holes by pointed disks. This restores the signed surfaces with their
endpoint disks, and every component meets old boundary. In particular
the capped diagram is balanced. Wind on the capped surface by
\cite[Proposition 3.15]{Jdiscs}, keeping the basis arcs, their
parallel opposites and the thin fingers off the points. We may
stabilize off the points. Ensure each circle has a crossing by taking
a finger in the complement of its own family to the first opposite
circle. If there is none in that component, stabilize there first.
Thin sweeps preserve admissibility since open patches witnessing the
old multiplicities survive, and the added strip has the jump of the
moving circle.

Every region now has a crossing corner. In a region with several
points, or an exterior region with a point, take a path from a corner
to one point avoiding the others. The boundary of a small neighborhood
of this path and the point gives a track from one color to the other.
Run a finger along the track just through the second color, cutting
off an interior pocket containing this point alone. Repeat as needed.
The finger avoids the point, so the drilled parametrization persists.

Make the diagram nice by the same algorithm as before, using thin
tracks off the points. Away from the tracks the old regions can only
be subdivided. A finger strip opens to the opposite bank at its
start, is cut at transverse crossings and closes at its tip. In a
slide the strip follows the retained circle and returns to the
starting bank. Thus neither strip joins distinct old regions off
the tracks or exposes a marked interior region to the boundary.
The moves are legitimate also with the point disks deleted. Mark
each remaining interior tile and choose the additional returns.
\end{proof}

\subsection{Labels and the positivity test}

Use the usual affine relative $\operatorname{Spin}^c$ labels
$\ell(x)$ on $X_P$, identifying differences by Poincar\'e duality
with $H_1(X_P)$. A difference is given by the state cycle along the
two families in opposite directions. Orient the meridians $\mu_i$
so that a domain $A:x\to y$ gives
\begin{equation}\label{eq:domain}
 \ell(y)-\ell(x)=q_P(n_P(A)),\qquad
 q_P(u)=\sum_{i\in P}u_i\mu_i ,
\end{equation}
where $n_P(A)$ is the vector of local multiplicities.

\begin{lemma}\label{lem:domains}
Suppose $P$ is full in some admissible presentation of $X$.
In any diagram displaying this tangle there is a unique domain
$x\to y$ with vector $u$ whenever $\ell(y)-\ell(x)=q_P(u)$.
In a presentation where $P$ is full, $u\geq0$ implies that the
domain is nonnegative. The integral homomorphisms on $H_1(X_P)$
positive on all $\mu_i$ span the rational dual.
\end{lemma}
\begin{proof}
The full drill is a handlebody by the spine calculation of
Lemma~\ref{lem:drill} below. Choose paths representing the state
cycle and subtract the specified copies of the meridians. The
result bounds a cellular chain in the spine consisting of the
punctured surface and the compression disks. It is unique because
there are no three-cells and $H_2(X_P)=0$. Changing a path by a
whole attaching circle alters only the disk part. Cap the holes
to get the domain. In degree greater than one the loop of paths in
the symmetric product bounds a Whitney disk since its fundamental
group is the abelianization of the surface group
\cite[\S4]{Jdiscs}. With the boundary paths fixed, the exterior
multiplicity fixes the domain of this disk. In a full presentation
the specified values determine every interior coefficient. They
agree at repeated marks in a region and vanish at exterior marks.

Taking $x=y$ identifies the integral kernel of $q_P$ with the vectors
of periodic domains. Equivalently one can use the same bounding
chain with empty state cycle. Admissibility in the full diagram and
rational polyhedrality show that the real kernel misses the
nonnegative orthant except at zero. For $P\ne\varnothing$ separate
the convex hull of the meridians from zero. The resulting open cone
contains a rational basis, which we can scale to integral tests.
For the empty list there is no restriction.
\end{proof}

In particular an arrow shifting labels by $q_P(u)$ for $u\geq0$,
$u\ne0$, strictly raises one common filtration. Thus on a finite
label support the positive part is nilpotent. This argument allows
relations of mixed sign among the meridians.

\subsection{Weighted changes of Heegaard diagram}\label{sec:weighted}

Give each disk the monomial $t^{n_P(A)}=\prod_{i\in P}t_i^{n_i(A)}$.
At $t=0$ the complex is that of the drill, and at $t=1$ it is that of
the filling. All our sums are finite. To compare $J$ marked just at
$P$ with an adapted presentation, we need an integer index statement
even in a filled structure with nontorsion first Chern class.

\begin{lemma}\label{lem:transition}
The two marked complexes are joined by a zigzag of polynomial chain
maps giving the prescribed diagram identifications on homology at
both specializations. For two terms $x\to y$ and $x'\to y'$ of one
arrow, of exponents $u,u'$, an input domain $A:x\to x'$ determines
an output domain $B:y\to y'$ with
\[
                 n_P(B)=n_P(A)+u'-u,\qquad \mu(B)=\mu(A).
\]
Here $\mu$ denotes Maslov index. The difference rule also holds
backwards.
\end{lemma}
\begin{proof}
Connect the punctured diagrams by the moves of
\cite[Proposition 2.15]{Jdiscs} with the naturality maps of
\cite[\S9]{JTZ}. Cap the marked holes at each step. The compressed
surfaces retain old boundary on every component. Parametrizations
extend over the disk products. Use admissible translates on the
capped multi-diagrams by \cite[Lemma 9.5]{JTZ}, with the paired
fingers off the points. This gives admissibility after puncturing
as well. Stabilizations can be taken near old boundary. Indeed,
moving a stabilization disk past a circle reroutes that circle by
a slide over the new meridian of its own family. This moves the
disk along any path in the punctured surface at the cost of
attaching-set equivalences. Near old boundary the new generator is
adjoined in multiplicity zero.

Weight continuation disks and triangles at the marked divisors.
Use split data in small disks there. Positivity gives nonnegative
exponents and additivity under breaking gives the chain equations
coefficient by coefficient. Multiplicity zero excludes the entire
small disk, so the constant counts are the punctured ones.
The continuation rule follows by adjoining $A$ to the second
class and subtracting the first. Diffeomorphisms transport domains.
We detail the extra issue at the top corner of a triangle.

Suppose the second family changes from $\boldsymbol\beta$ to
$\boldsymbol\gamma$ by equivalences off the points. Every periodic
domain of this pair has zero marked vector. Indeed the swept strips
and slide pairs of pants express each new circle in the old family,
and these relations generate all relations by independence of the
old circles. Thus for this pair the drilled meridians are independent,
by the filling sequence. The pair represents the doubled compression
body, with the base punctured on drilling. Its homology is supported
in a single relative structure, as is seen in the small translate
diagram where the changes of generator use bigons off the points.
The top generator is the one of \cite[Lemma 9.2]{JTZ}, in the
standard structure with zero absolute Chern class.

To get a polynomial cycle for this corner, split the constant
complex onto homology in drilled labels and relative integer grading
in the filled standard structure. Transfer the positive differential
terms using the finite series of Lemma~\ref{lem:eliminate} below.
Here one can filter by the sum of the independent meridian coordinates.
The new differential on homology is zero since only one label occurs.
The lifted top generator specializes at one to the top generator,
by the homogeneous contraction. For two of its terms $(z,v),(z',v')$
there is a domain $Z:z\to z'$ of index zero with
$n_P(Z)=v'-v$. Indeed their filled structures and degrees agree,
and the independent meridians force the vector by the drilled label
difference. This construction avoids presuming that an unweighted
cycle is already a weighted cycle.

Use this lift in triangle multiplication. At both specializations
this gives the ordinary transition. Following
\cite[proof of Lemma 9.4]{JTZ}, let $T,T'$ be the two index-zero
triangles. The output states are in the same filled structure by
the product trace. Choose a domain $B_0$ between them. The difference
\[
                       A+Z+T'-T-B_0
\]
is triply periodic. Remove its $\boldsymbol\beta$ boundary with the
periodic strips and pants of the changing pair. The remainder is
an output periodic domain, which we add to $B_0$. This operation
transports an input periodic class to the same class in the product
trace, since the replaced disks and strips lie in the common
compression body. The periodic index formula therefore gives the
same Chern evaluation there, while the changing-pair term has index
and marked vector zero. Index additivity gives $\mu(B)=\mu(A)$,
and counting at the points gives the asserted formula with
$u=n_P(T)+v$ and $u'=n_P(T')+v'$. The calculation is reversible.
Interchanging the families gives the other change of curves.
\end{proof}

\begin{corollary}\label{cor:coordinates}
Contract the zero-$P$ differential of the complex of $J$ to its
homology in drilled labels and relative integer degree. Perturb by
the remaining terms. In the state basis of the adapted diagram
given by punctured naturality, the reduced complex is its weighted
complex, with the ordinary filled identification at one.
\end{corollary}
\begin{proof}
For fixed drilled label the unique domains of vector zero define
the relative integer grading. Use the same splitting on each copy
of the states indexed by $w\in\mathbb Z^P$, relating copies by
domains with vector equal to the difference of indices $w$.
In each transfer path the contracting homotopy has degree opposite
to a disk arrow. Thus the difference rule of
Lemma~\ref{lem:transition} survives contraction and composition.
After reduction the constant changes are isomorphisms preserving
these differences. Factor out the constant map and invert the
remaining identity plus strictly increasing operator by a finite
series, using Lemma~\ref{lem:domains}. This handles reversed arrows.

The adapted constant complex has zero differential and distinct
state labels. In these coordinates the constant transition is the
identity. Compare any further term $x\to y$ of exponent $u$ with
$x\to x$. The difference rule gives a domain $x\to y$ of vector
$u$ and index zero. Full marking gives nonnegativity. On a nice
diagram a nonzero such domain has positive index by the Euler and
point measures if a corner changes, and is excluded by admissibility
otherwise. On the old diagram $\mathcal H$ extend by zero across
the band to obtain a domain from $xc$ to $yc$ on $\mathcal H'$.
Subdivision leaves the Euler measure unchanged and the point
measure at $c$ is zero. This gives the same contradiction. Thus the
reduced transition is the identity polynomial, proving both claims.
\end{proof}
\section{Drilling and the two bypasses}\label{sec:drill}

A full set of marks $D$ on a diagram of $X$ gives two ways to
distinguish its states. On the Heegaard side, drilling at $D$ leaves no
interior regions, so the differential vanishes. On the monopole side,
cutting the drill $X_D$ along disks gives one line per state. We first
identify their relative gradings. We then construct a complex $K_D(t)$
in which setting $t_i=0$ keeps the $i$th hole open and setting $t_i=1$
allows it to be filled. The identification at zero will follow from
ordinary link surgery. The assertion at one needs a separate argument
in Proposition~\ref{prop:cap}.

\subsection{Four intersections with the sutures}

We recall the surface grading in the untwisted extremal group, with
$\langle c_1,[R]\rangle=2g-2$ for the distinguished surface of genus
$g$. We take $g$ sufficiently large for all the surfaces under
consideration. In particular, all contributing structures are
nontorsion. The coefficient and grading conventions are those of
\cite[p.~215 and \S\S 2.2--2.3]{LY}. For a properly embedded oriented
surface $S$ meeting the sutures $\delta$ transversely, put
\[
 c(S)=\tfrac12|\partial S\cap\delta|-\chi(S).
\]
Admissibility means that each component of $\partial S$ meets
$\delta$ and $c(S)$ is even. Write $i(S)$ for half the Chern
evaluation on a closed extension. We use the invariance, simultaneous
grading and support bound
$|2i(S)|\le c(S)$ of
\cite[Theorems~2.24, 2.42 and Proposition~2.30]{LY}.
In particular a product disk has only degree zero, and cutting along
it preserves the group.

For a disk $A$ meeting the sutures four times, let $A^+,A^-$ be its
two stabilizations. The signs refer to the given oriented sutured
manifold. Set
\begin{equation}\label{eq:disk-index}
 \lambda(A)=2i(A^+)-1=2i(A^-)+1 .
\end{equation}
Indeed $i(A^+)=i(A^-)+1$ by
\cite[Definition~2.38 and Theorem~2.40, $p=-1$, $k=1$]{LY}.
Both stabilized disks have $c=2$, so $\lambda(A)\in\{-1,1\}$ and
$\lambda(-A)=-\lambda(A)$. Positive stabilization preserves the
result of cutting, and reversing orientation exchanges the two signs
\cite[Lemma~2.24 and Remark~2.25]{GL}.

For disjoint disks $A_j$ as above, the simultaneous summand with
$\lambda(A_j)=\epsilon_j$ is the group of the cut along the oriented
disks $\epsilon_j A_j$, whenever the cut is balanced. To see this,
positively stabilize the oriented disks in disjoint neighborhoods.
The required summand is the joint top degree. Realize the closed
extensions disjointly, using a balanced pairing on each six-point
boundary, for instance $(12)(36)(45)$ in cyclic order. Each pairing
has two traces on either end. Give every pairing arc its own auxiliary
band and join the remaining inner boundaries by a connected surface.
The traces can be matched on the two ends since cutting the pairing
arcs leaves a connected complement and each cut region meets the
auxiliary part. Smooth $R$ with the extensions. Its class and Euler
characteristic are the corresponding sums. By adjunction its extremal
summand is the intersection of the individual top summands. This is
the closure of the cut in the proof of
\cite[Proposition~6.9, pp.~343--347]{KMexc}, with the grading
description in \cite[Remark~2.31]{LY}. The disks meet the suture
annuli in spanning arcs and have no closed intersections with the
complementary regions. The genus may increase by one per stabilized
disk. We use the identification of dimensions across genera here.

We will encounter unions of balls balanced only in the aggregate.
If each sphere carries sutures, the group has dimension one when each
carries exactly one, and vanishes otherwise. Join the balls along a
tree of product one-handles, each merging two sutures and preserving
the group. A ball with one suture is a product. If the resulting ball
has several sutures, a complementary planar region has at least two
boundary circles. A loop parallel to one of them compresses in the
ball and is nonseparating on the corresponding closed end, since the
connected auxiliary surface joins the two sides. Compression lowers
the genus in the same homology class, violating adjunction at the
extremal evaluation.

\subsection{The lines of the drill}

We use the topology of the full tangle of
\cite[\S 3]{BLY} and the crossing disks of
\cite[\S 2.2]{BLSY} and \cite[\S 8.1]{Jia}.
The following calculation uses monopole surface decompositions.

\begin{lemma}\label{lem:drill}
Suppose that the diagram is connected and fully marked. Then $X_D$
is a handlebody. If $o_q(x)$ records whether a state $x$ uses a
crossing $q$, there are oriented four-point disks $D_q$ with
\[
 M(X_D)=\bigoplus_x \mathbb{F}_2 b_x,\qquad
 \lambda(D_q)(b_x)=2o_q(x)-1 .
\]
Here $b_x$ denotes the unique nonzero vector in the specified
simultaneous summand.
\end{lemma}

\begin{proof}
In each complementary region of the punctured diagram cut along
proper arcs times the height interval to leave a ribbon neighborhood
of the attaching circles. Indeed each region has free boundary. Use
arcs ending there to remove its genus, join free boundary intervals
or circles, and separate the collars of the attaching graph. Extra
holes require only extra product cuts. Keep a product component if
there are no attaching circles.

The ribbon model consists of a ball for each circle and a tube for
each crossing. For the local description take horizontal $\alpha$
compressed below and vertical $\beta$ above. In a crossing cube with
coordinates $(x_1,x_2,s)\in[-1,1]^3$, cone to the center the two
top edges $x_1=\pm1$, the two bottom edges $x_2=\pm1$ and the four
vertical edges. The resulting disk $D_q$ separates the two strips.
The vertical edges carry its four suture points after rounding.
Along one circle, gluing up the strips gives a solid torus, and
compression on its designated side cancels the closing handle. This
gives the asserted balls. Restoring tubes and product handles proves
the handlebody assertion.

Orient $D_q$ so that cutting pairs the tracks at equal $x_1$ on the
horizontal strip and at equal $x_2$ on the vertical strip. These
pairings occur together because the two disk copies have opposite
signs and the intervening arcs of the top and bottom faces alternate.
Thus this cut joins the two tracks at each end on both balls. The
other cut continues the tracks separately on both. On a cyclic
strip with $a>0$ joins there are $a$ sutures, one per gap between
joins. With no join there are two, including for a circle with no
crossings.

Each four-point cut increases both signed Euler characteristics by
one. On each side, cutting the two arcs adds two and attaching the
disk along two intervals subtracts one. Every final sphere carries
sutures, so the signed cut is balanced. Our calculation for balls
now gives a line precisely for one join on each circle, which is the
condition defining a state. If there is no state the group vanishes.
The diagram with no attaching circles gives the single empty state.
\end{proof}

\begin{lemma}\label{lem:labels}
The differences of the surface labels of $b_x$ are the evaluations
of the state-cycle differences in $H_1(X_D;\mathbb Z)$, up to a
single simultaneous sign and the factor two for doubled degrees.
In particular the labels distinguish all the states. Under a filling
the state cycles project by the map on first homology.
\end{lemma}

\begin{proof}
Use the spine dual to the crossing disks and the extra product cuts.
The paths defining a state difference run in the ball of one color
until they change color. At each change they cross the corresponding
tube once. The coefficients on those tubes are the differences of
occupations, with one convention for ordering the colors, and the
coefficients on product cuts vanish. The same holds for half the
differences in \eqref{eq:disk-index}. A separating disk has constant
occupation since no cycle has a nonzero coefficient on a separating
edge. The sign is uniform because the local model uses the two
ordered, unoriented strips at every crossing. The same paths still
compute the state cycle after any holes are capped.

For completeness, the disks dual to the edges off a spanning tree
give an integral basis of relative surface classes. For another
nonzero class take signed parallel copies of these disks, stabilized
to admissibility, and realize the disjoint extensions in a common
closure. Additivity of evaluation gives the claimed linearity of
differences, since homologous admissible representatives of a
nonzero class have gradings differing by translation
\cite[Theorem~2.43]{LY}. This argument also works for changed
sutures on the handlebody after arranging marks on the basis disks.
Adding product handles adds only their cocores to the kernel of
restriction in cohomology. These have width zero. Moving the bands
to the auxiliary side preserves the extensions of disks away from
the feet, and therefore preserves the relative differences.
\end{proof}

\subsection{The four positions at a meridian}\label{sec:mixed}

We adapt the two bypasses in \cite[\S\S 3, 6--7]{BLSY} and
\cite[\S\S 8.2--8.5]{Jia}. Their role here is to produce two
surgery maps with the same outgoing sutures but different effects
on the surface degrees. To compare their targets by ordinary closed
cobordisms we retain a fourth position at each mark.

At mark $i$ let $m_i$ be opposite to the drilled suture orientation.
Thus $-m_i$ agrees with the state-cycle meridian $\mu_i$ of
\eqref{eq:domain} up to the same sign for every $i$. From each
end of the drilled strand choose a return
arc in the corresponding signed region to an old suture. These arcs
can be made disjoint by successive slits from holes to old boundary.
Band the meridional suture to the old sutures along both arcs and
make $n_i$ full turns, with a positive turn induced by surgery of
coefficient $-1$ relative to the boundary. Put the turns before a
straight portion of the annulus in positive coordinates
$(x,\theta)\in[-1,1]\times\mathbb R/\mathbb Z$, with $x$ increasing
from the positive to the negative side and $\theta$ increasing along
$-m_i$. The through sutures at $0,1/2$ point to decreasing and
increasing $x$, respectively. The two bypass arcs are
\[
 (u_\sigma+\varepsilon s,b_\sigma+s),\quad 0\le s\le1,
 \qquad b_+=0,\quad b_-=1/2 ,
\]
in disjoint short $x$-intervals. Close each arc through its own
product one-handle and push it into the interior with the boundary
framing. Denote the resulting knots by $C_i^+,C_i^-$.

For either arc let $l_j,r_j$ be the left and right ends at its
three successive crossings. The local pairings for the three
slopes are
\[
\begin{array}{c|ccc}
 \infty&l_1r_1&l_2r_2&l_3r_3\\
 0&l_1r_3&l_2l_3&r_1r_2\\
 +1&l_1l_2&r_2r_3&r_1l_3 .
\end{array}
\]
At slope zero the annulus to the pushoff caps to a product disk.
Cutting it leaves the through pair $l_1r_3$ and the two joins.
For slope $+1$ the shear along the knot adds one longitudinal
turn across the annulus. In a lift with feet $0,s_0$ and middle
crossing $p\in(0,s_0)$ the two paths at transverse parameter $v$
change from $(s_0-1)v,p$ to $s_0v,p+v$. Cutting the one-handle
now gives the last row, as in \cite[Lemma~8.8]{Jia}.
The exterior joins $r_1$ to $l_3$. In the middle row both through
arcs gain one turn, for either sign. In the last row for $C_i^+$
the exterior closes a meridian with the drilled orientation.
Shortening the two other returns inside their twisting strips and
then across the bands restores the drilled sutures. We use this
last identification only for the positive choice.

Write $0$ for the initial closure and $+,-$ for the two outputs
at slope zero. The latter are closures of the same pair with one
additional twist. We next explain how to arrange their comparison
while tracking a spanning family of surfaces.

\subsection{The shift of a bypass}\label{sec:shift}

For a test $S$ write $a_i(S)=\partial S\cdot m_i$. Use the open
cone of Lemma~\ref{lem:domains}, reversing it if necessary, to
take an integral list spanning
$H^1(X_D;\mathbb Q)$ and strictly positive on the $m_i$.
One may include additional tests pulled back from a filling or a
compression. We shall use either tests with nonnegative evaluations
or differences of such tests. Prescribe a circle-valued representative
on each annulus, a covering of degree $a_i(S)>0$ in the $m_i$
coordinate or a constant if $a_i(S)=0$. This is possible by a collar
homotopy. Choose a regular level missing the constants, placing all
its strands in a narrow strip near $\theta=1/4$ in consecutive groups,
oriented to decreasing $x$. Away from the patches, fingers from old
suture intervals, transferred by inverse isotopy to the curves,
provide marks on each remaining boundary component.

\begin{lemma}\label{lem:shift}
A common closure can be chosen so that a positive bypass preserves
the selected doubled evaluations and a negative bypass, with its
target identified with the positive target, changes them by
\begin{equation}\label{eq:bypass-shift}
 f_i(S)=-2a_i(S).
\end{equation}
The assertion concerns supporting endpoint summands. It also holds
for the two detours of a single transverse strand in an isolated
annular patch, with a common exterior stabilization when necessary.
Neither assertion requires a lower bound on the twist.
\end{lemma}

\begin{proof}
We give the local choices since surfaces can meet several meridians.
Follow the construction of \cite[Lemmas~8.4--8.6 and
Proposition~8.7 through (8.2)]{Jia} in each patch. Bend the strip at
both ends across the level-zero suture and back. At the two inner
crossings add a product one-handle and band the strands through it.
The orders at the feet are opposite, so parallel bands separate one
local boundary circle per strand. The remaining boundary is exterior.
For the positive detour pass just below the initial endpoint at level
zero. For the negative one pass just above the final endpoint at
level $1/2$ modulo one. Each circle now has two marks and misses its
own thin attaching disk. Keep the positive copy nearer zero, with
the two families disjoint. After the additional turn the detours have
the same ordered marks. Indeed for a common one-turn profile $v(x)$
the lift of $\theta-v(x)$ goes from $(0,1/2)$ to $(-1,-1/2)$ and
meets $0,-1/2$ in order. Cutting along the sutures then identifies
the arcs by isotopy in disks, respecting their order in the strip.

At the input absorb the two bypass handles into the auxiliary
surface, retaining the return handle. The two detours are a positive
and a negative stabilization of the same local circle. Along the
first detour the new endpoints occur in the order on the suture,
along the second in reverse order. Switch from the farthest strand
from zero to the nearest. Nest the two groups of bigons so that the
next lower bigon is innermost and the new upper one is innermost on
its side. Each switch straightens one arc, moves it through the
intervening sector and forms the new bigon. All other boundary
components are fixed. The unstabilized circle is disjoint from the
sutures, but both stabilized endpoints are admissible, as required
by \cite[Theorem~2.40]{LY}. Thus each switch lowers the doubled
evaluation by two. For the single unbanded strand use the same two
detours and, if needed, first stabilize at a fixed exterior site
on that boundary component.

Here are the common extension choices used in this calculation.
Split the return strips lengthwise between the local and exterior
edges of the bands. Retain an auxiliary pairing arc on each local
two-mark circle and one for each bypass cocore. Give every such
arc its own dual. Outside, algebraic intersections between boundary
curves of any two tests sum to zero since both bound in the core.
Pair opposite intersections, using fingers from free suture intervals
to put one of each pair on each side. Isolate each crossing by marks
on its four ends and pair the two ends of each segment. This produces
matching once-intersecting pairs of traces in the canonical end
orientations. Pair remaining opposite marks and add regular detours
with their new marks paired together on the side needing extra
traces. The trace counts on the two ends then agree, so the closed
extensions are admissible. Realize the pairing arcs by separate
auxiliary bands, joining their remaining inner boundaries to a
connected surface. After removing the punctured tori of the crossing
pairs, the other traces have connected cut complement by the duals.
Enlarge the local regions to matching one-boundary subsurfaces of
the two ends, using spare genus, disjoint for distinct marks.
Surface classification gives a gluing matching all the traces.
For a finite list of comparisons reserve the largest required
number of slots for parallel strands, using the same slots for
common tests. An unused two-mark circle and its pairing arc can
remain in the local patch independently of the exterior bands.

After surgery, move the recovered product handle and unused bypass
handle to the auxiliary side. The identified outgoing strips and
their auxiliary arcs still have matching ends and duals. Let $G_+$
and $G_-$ be the resulting identifications from negative to positive
output coordinates on the two ends, pulled back before gluing. Choose
the gluing $h$ first on positive trace collars, then prescribe
$G_-^{-1}hG_+$ on the corresponding negative collars. They are
disjoint, and the preceding connected-complement construction extends
the prescription. The discrepancy $G_+^{-1}h^{-1}G_-h$ is supported
in the local patch and fixes the selected collar in negative
coordinates. The corresponding discrepancy fixes the positive collar
in positive coordinates. Thus in each sign the closed extensions pass
by products through the surgery and the gluing comparison. The
difference at the source gives exactly \eqref{eq:bypass-shift}.

For a single test one may also choose a closure adapted to that
test alone. Keep the active bypass handle, absorb all unused bands
and match the auxiliary surfaces relative to the core at the same
large genus. A change of gluing is a composition of surface twist
maps and inverses \cite[Definition~2.10 and Theorem~2.13]{LY}.
The twists commute with the interior surgery on homology by
disjointness, with the same comparison on the target after absorbing
the recovered handle. The surface grading is invariant under the
comparison by \cite[Theorem~2.24]{LY}. Hence the single-test
calculation applies to the given edge.
\end{proof}

\subsection{Intervals of surgeries}\label{sec:intervals}

Cut the local auxiliary subsurface along the selected trace collars.
Each trace has a separate dual, so the cut surface is connected.
Reserve enough extra genus to leave genus at least two. The gluing
change can now be written $p_-p_+^{-1}$ with $p_\pm$ positive words
in nonseparating twists. Indeed such twists and their inverses
generate the mapping class group relative to the boundary
\cite[Corollary~4.16]{FM}. Move the inverse letters to the right by
conjugation. In coordinates where the positive gluing is the
identity, put the gluing $p_+^{-1}$ at a new vertex $b$. The arrows
in this direction are
\[
 0\longrightarrow +,\qquad 0\longrightarrow -,\qquad
 b\longrightarrow +,\qquad b\longrightarrow - .
\]
The first two are the bypass surgeries. The last two are the words
$p_+,p_-$, realized by surgeries of coefficient $-1$ on successive
levels of the distinguished surface. Each letter gives an
isomorphism on extremal homology. Its surface-framed third term
compresses the distinguished surface, so adjunction and the ordinary
surgery triangle apply \cite[Proposition~2.11]{LY}. Each word
constitutes one arrow irrespective of its length.

Take the product of these graphs over $D$. Put the extremal part of
the monopole $\check C$ complex at each vertex, with a common
distinguished surface off the surgery levels. An interval $v<w$ with
$r$ changing positions is Boolean. Its cobordism attaches $r$
disjoint blocks of handles, one per change. Write $d_{wv}$ for the
count over the $(r-1)$-dimensional permutohedron of metrics on this
trace and $d_{vv}$ for the ordinary differential. As in
\cite[Lemma~8.10]{Jia}, we give the negative bypass in direction
$i$ weight $t_i$. Define $K_D(t)$ by the matrix
\begin{equation}\label{eq:interval}
 \Delta_{wv}=\left(\prod_{i:\,v_i=0,\ w_i=-}t_i\right)d_{wv}
 \quad(v\le w),\qquad
 \Delta_{wv}=0\quad(v\nleq w).
\end{equation}
The $t_i$ are commuting variables over $\mathbb{F}_2$. Write $K_D(0)$ and
$K_D(1)$ for the two constant specializations. The empty product of
graphs gives the single closure complex.

\begin{lemma}\label{lem:ordinary-cube}
The interval families can be chosen compatibly so that
$\Delta^2=0$. On the subgraph with positions $0,+$ the total complex
computes $M(X_D)$, with a single translation of each simultaneous
surface degree. The corresponding assertion holds on every positive
face, drilling in the varying directions.
\end{lemma}

\begin{proof}
First take Bloom's families for the positive link $(C_i^+)$ on the
extended surgery lattice. In the notation of
\cite[Theorem~4.11, Remark~4.12 and
Proposition~5.6]{Bloom}, digits $0,1,\infty$ mean the three slopes
$\infty,0,+1$ in our table. For the exterior intersection convention
$\mu\cdot\lambda=-1$ the ordered slopes are represented by
$\mu,\lambda,-\mu-\lambda$. Retain the actual Boolean families at
$0,+$.

For the other intervals we need only the boundary construction of
\cite[\S 2 and Lemmas~4.3, 4.7]{Bloom}. We detail
its extension since a comparison word can have several handles.
Put its curves on distinct levels in the prescribed order, giving
one framed link for that block. Cut only before or after the
entire block. Extend the height order of the positive subsystem to
a linear extension of the product order, leaving room between
successive heights. At a source position the local cut at a height
$a$ is horizontal. At a target position augment it by the tunnels
from $a$ to the attaching level and the corresponding disks in the
handles, with radii strictly increasing with $a$. Use one tunnel per
component of the framed link. Rounding gives nested cuts on a chain.
For a fixed local position the region between two such cuts is a
product, parametrized in the target case by increasing the height
and radius together. Use these product coordinates and the fixed
identification with the target piece even when that target has two
possible incoming arrows. Thus the part between two comparable
cuts is the chosen trace for that subinterval and its identifications
agree on iterated cuts.

For each maximal chain vary the $r-1$ intermediate neck lengths in
$[0,\infty]$. Identify zero faces by deleting the corresponding
cut. At each infinite face prescribe the two shorter families on
the factors. These prescriptions agree at corners by the product
coordinates just described. Extend the remaining data in increasing
dimension, starting with common finite faces, relative to the
previous choices. The only breaks required are at connected cuts.
At the vertices take small regular perturbations in the exact
class. Nonzero evaluation on the common distinguished surface
excludes reducibles. The compactified one-dimensional counts, with
the regularity and collar choices of Section~\ref{sec:transfer}, give
\[
 \sum_{v\le u\le w} d_{wu}d_{uv}=0 .
\]
Finite internal faces occur twice. The two monomials at any break
multiply to the monomial of the interval, proving the weighted
identity.

On the positive face use the maps $F_k$ of
\cite[\S 7, proof of Theorem~4.11]{Bloom}. Each
passes from two successive positions to the third, including all
terms in the other varying positions. Filtering by those positions
reduces the equivalence to the ordinary surgery triangle on each
diagonal. The distinguished surface and the positive extensions
are in the common complement, so the equivalences restrict to their
evaluations. After the third resolution move the temporary bands
into the auxiliary product and straighten the returns, as in the
slope calculation. Lemma~\ref{lem:labels} and the width-zero
cocores identify the differences of the resulting labels with those
of the drill. This accounts for the possible translation on the
whole face. If the Boolean metrics have been changed, insert a
continuation as one more interval direction, keeping the same
product surfaces. The resulting triangular chain map is an
equivalence by its diagonal continuation maps.
\end{proof}

\subsection{Transfer to the state lines}

Write $V_D=\bigoplus_x\mathbb{F}_2 b_x$ for the space of
Lemma~\ref{lem:drill}. For a differential $d$, a splitting onto its
homology consists of representatives $a$, projection $p$, and $h$
inverse to $d$ from boundaries to a chosen complement of cycles,
zero on the other summands. Thus
\[
 pa=1,\qquad dh+hd=1+ap,\qquad ha=ph=h^2=0.
\]
We adapt the transfer construction of Baldwin, Li, Sivek and Ye
\cite[\S\S 8.1, 9.1]{BLSY}. Following Jia \cite[\S 8.14]{Jia},
we fix the splittings before choosing which strands to fill,
using the same splitting whenever a complex reappears.
For the moment require the vertex splittings to respect the closed
$\operatorname{Spin}^c$ structures and the last splitting to respect
the simultaneous surface degrees. Section~\ref{sec:transfer} will
impose an additional degree condition to determine the higher
entries.

\begin{lemma}\label{lem:eliminate}
For a fully marked admissible diagram there is a polynomial
differential $d_D(t)$ on the state lines and a polynomial map
\[
 I_D(t):(V_D\otimes_{\mathbb{F}_2}\mathbb{F}_2[t_i\mid i\in D],d_D(t))
       \longrightarrow K_D(t)
\]
which is a homotopy equivalence after every specialization. We
have $d_D(0)=0$. For each nonzero term $t^u b_y$ in $d_D(t)b_x$,
$u\ne0$ and the doubled degrees change by
$-2\sum_i u_i a_i(S)$. In state-cycle coordinates the change
is $q_D(u)$ up to a single global sign.
\end{lemma}

\begin{proof}
First split each vertex onto its homology. With $A$ the strictly
off-diagonal part of \eqref{eq:interval} and $(a_0,p_0,h_0)$ the
sum of the vertex splittings, the induced differential is
\[
 p_0 A\sum_{j\ge0}(h_0A)^j a_0 .
\]
The inclusion is the same series applied to $a_0$ without $p_0A$.
Both sums terminate by strict increase in the graph. In each
interval select the negative extension at the input in precisely
the directions changing from $0$ to $-$. All these chosen
extensions pass by products through every subinterval. The
homotopies preserve the closed structures. Thus one compares the
two choices of detour only at the supporting endpoints, where
Lemma~\ref{lem:shift} applies. In particular there is no requirement
on the difference of the two evaluations on an intervening
acyclic summand.

Next split off $b,-$ one direction at a time. In that direction
write $U$ for the entire block $b\to-$, including its transverse
terms. Its diagonal $U_0$ consists of isomorphisms by construction.
The remaining part $U_1$ strictly increases the other positions,
so
\[
 U^{-1}=\sum_{j\ge0}(U_0^{-1}U_1)^jU_0^{-1}.
\]
With $A_-$ the block $0\to-$ and $B_+$ the block $b\to+$,
add $B_+U^{-1}A_-$ to the old $0\to+$ block. Indeed replace the
$b$ variable by its sum with $U^{-1}A_-$ on the $0$ variable and
the $+$ variable by its sum with $B_+U^{-1}$ on the $-$ variable.
The block equations for the square of the differential say that
these substitutions intertwine the differentials internal to the
layers. They separate the contractible cone of $U$. Every correction
uses $t_i$ once in the eliminated direction. Its transverse paths
are monotone and the diagonal inverses preserve all degrees.
Consequently the remaining differential $\mathcal D(t)$ on the Boolean
positions still has the shift claimed for every monomial, and
$D_+=\mathcal D(0)$ is exactly the transferred positive complex.

By Lemma~\ref{lem:ordinary-cube} its homology is $V_D$ with the
specified labels. Take a splitting $(a,p,h)$ for $D_+$. Put
$E=\mathcal D(t)-D_+$ and set
\begin{equation}\label{eq:positive-transfer}
 J(t)=\sum_{j\ge0}(hE)^j a,\qquad d_D(t)=pEJ(t).
\end{equation}
Every term of $E$ contains a negative choice. The negative of
one strictly positive test degree therefore increases along $E$
and is preserved by $h$. Only finitely many degrees occur, so
these sums too are finite, even though exponents can now repeat.
With no directions $E=0$.

For either perturbation step, the relation
$D_+E=E(D_++E)$ gives $(D_++E)J=Jd_D$ by substitution.
Since $pJ=1$, it follows that $d_D^2=0$. The inclusion is a
quasi-isomorphism by the finite filtration just used, on whose
associated graded it is $a$. The same verification with the
vertex order proves the first transfer. Over the field the
specialized quasi-isomorphisms are homotopy equivalences. Compose
$J$ with the sections of the block cancellations and the vertex
inclusion to obtain $I_D(t)$. The shifts add through all three
steps. By Lemma~\ref{lem:labels} they specify the state-cycle
difference up to the common orientation convention, which will be
fixed in Lemma~\ref{lem:orientation}.
\end{proof}

\subsection{The coefficient of an empty polygon}

The degree restriction in the next section requires knowing the
actual coefficient on each empty move. We prove this before using
any index bound. Only the ungraded assertion of
Proposition~\ref{prop:cap} enters the argument. Its proof uses the
two detours and the disk splitting above, independently of the
calculation that follows.

\begin{lemma}\label{lem:unit}
Let the diagram be nice, with one mark in each interior tile and
no others. For every directed empty embedded bigon or rectangle
$W$ from $x$ to $y$, the coefficient of $t^{n_D(W)}$ between
$b_x$ and $b_y$ is one, in the direction specified by the common
sign in Lemma~\ref{lem:eliminate}.
\end{lemma}

\begin{proof}
Let $V$ be the marks in $W$. Set $t_i=1$ for $i\in V$ and $t_i=0$
otherwise. By Lemma~\ref{lem:eliminate}, Proposition~\ref{prop:cap}
and Lemma~\ref{lem:ordinary-cube}, the homology dimension is
$\dim M(X_{D\setminus V})$. In this use of positive convergence
one first cancels the comparison positions in the remaining
directions at zero. The specialization keeps exactly the terms
supported on $V$. No nonzero periodic domain can be supported
there. Its boundary would include a full attaching circle lying
in a disk, impossible by independence of the circles of each
color in the surface. A two-cycle supported in the disk is zero
as well. Hence distinct monomials for the same ordered pair
cannot cancel in this specialization.

We adapt Jia's disk decomposition and block count
\cite[Lemma~9.3 and proof of Proposition~9.1]{Jia} to monopole
homology. As in \cite[\S 3 and Example~9.2]{Jia}, we distinguish
the different visits of an attaching circle to $W$. Call each
visit a strand, including each boundary side. A rectangle is a
rectangular array of squares. A bigon is the quotient of such an array by its
central half-turn. Indeed Euler measure gives respectively zero
or one bigon tile. In the latter case double the disk with a
branch point at the center of that tile, modeled as a square
modulo the half-turn. In either case the flat square tiling now
develops with four right turns and straight intervening sides.
Its boundary runs once around a rectangle, so the development
has degree one there and gives the asserted array. In the
branched case the involution preserves the central tile and
acts by the half-turn.

Partition states by their points outside $W$ and the individual
strands occupied inside it. The corner equation preserves each
block because contributions at the two ends of each tile side
cancel on its strand. With $k$ occupied strands of each color,
a block has $k!$ states for a rectangle and $2^k k!$ for a
bigon. Indeed the occupied strands of each color have distinct
global labels, and each pair of opposite colors meets once in
the rectangle or twice in the quotient.

We claim that the dimension of the partially filled group is
the number of singleton blocks. Perform the product cuts away
from the marked filling annuli, and use all crossing disks off
$W$. In the ball of each label, the consecutive tube feet along
one visit, joined by the intervening strip faces opposite the
compression, form a disk on the sphere. Enlarge it just past
both ends and both tracks, and push its interior into the ball.
This gives a four-point disk. Different visits are separated
by open gaps, even when they belong to the same label. The
filling circuits use only feet and intervening strips of the
visits, so the cuts miss their thin annuli.

Call a visit active if the cut gives continuations on the separated
string and a join on the residual ball. The opposite choice caps
the string and continues the residual tracks. The residual ball
has one suture precisely when the exterior occupations and active
visits of that label total one. The separated string with caps
models an interval. The one with continuations models a closed
label with an extra closing band and its compression. These
descriptions respect the filling annuli, since on the disk
complementary to the string the pairing determines the two arcs.

After gluing the feet and filling the tiles we thus have a
thickening of $W$ with one closing band per active strand and
one compression per band. Each compression goes once over its
own band and misses the others, leaving a ball with sutures
given by the boundary of the banded surface. For $r,s$ active
strands of the two colors the surface has Euler characteristic
$1-r-s$. The closed strands form a basis of first homology by
the band cocores. In a rectangle the cross-intersection matrix
is all ones after coherent orientations. In a bigon it is zero
since the two crossings have opposite signs. Thus the skew form
has rank two for a rectangle with $rs>0$ and zero otherwise.
The suture count is $r+s-1$ in the first case and $r+s+1$
otherwise. Every ball has sutures and the union is balanced
as in Lemma~\ref{lem:drill}. A single suture on the local ball
requires $r=s=0$ or a rectangle with $r=s=1$. Together with
the residual-ball condition these are exactly the singleton
blocks. This proves the claim.

Every singleton survives, since no nonzero diagonal domain is
supported in $W$. The dimension calculation forces every other
block to be acyclic. The block of the two endpoint states has
size two. Emptiness puts their common points outside the disk,
so $k=2$ for a rectangle and $k=1$ for a bigon. Only one
direction is allowed by positivity and uniqueness on $V$.
Its coefficient is therefore one, and the unique monomial is
the one asserted.
\end{proof}

\subsection{A surface test on a filled manifold}

We record a consequence for use in the surgery triangle of a
contact compression. This consequence uses the differential
calculation of Proposition~\ref{prop:differential} below. Its
proof does not require the choice of direction in
Lemma~\ref{lem:orientation}.

\begin{corollary}\label{cor:surface}
For connected balanced $X$ with $H_2(X;\mathbb Z)=0$, the
dimensions of $H(X)$ and $M(X)$ in any prescribed relative
surface grading agree up to translation and reversal of the
grading. In particular one group is supported in a single
degree if and only if the other is.
\end{corollary}

\begin{proof}
Use half the doubled degree on the monopole side and evaluation
of relative structure differences on the Heegaard side.
For a zero test only total dimension is needed. Choose an
admissible nice diagram, fully marked as in Lemma~\ref{lem:unit}.
The boundary is connected by the homology sequence of the pair.
Represent the dual cohomology class by a map to the circle
constant near each drilled strand and its two returns. Each
such union is a tree, and the trees are disjoint, so these
prescriptions are obtained by homotopy extension. A regular
level away from those values avoids every local operation.
Supply the necessary boundary marks off the patches and include
this transverse surface in the common extensions.

All its $a_i$ vanish. The two splittings can be made in its
degree since the test is determined by the simultaneous
differences. At one, $I_D(1)$ preserves the degree. The caps in
Proposition~\ref{prop:cap} preserve the same product test and
absorbing the bands preserves differences. On the lines,
Lemma~\ref{lem:labels} gives the degrees of the filled state
cycles. By Proposition~\ref{prop:differential} the specialization
on these lines is the Heegaard differential up to simultaneous
transposition. Transposition within each homogeneous block
preserves its homology dimension, which proves the assertion.
\end{proof}
\section{The differential on the state lines}\label{sec:transfer}

The ordinary relative grading of a closed vertex can have period
two. We need a period larger than the number of states. We obtain
it by remembering a trivialization along each of several copies of
the distinguished surface. A solution will supply the homotopy
class of the trivialization, even when the metric varies in a
counting family.

\subsection{Framings on long spatial collars}

Insert a product between the two ends of each preclosure. Mark a
copy of the distinguished surface $R$ at each end of this product
and between consecutive letters of the gluing words. Allow empty
slots. Each surgery changing the gluing has its own slot, with no
new time cut in the interval family. Transport these parametrizations
under the product identifications of Section~\ref{sec:intervals}.
All changes of parametrization occur between marks. We may add
finitely many gluing comparisons of this kind.

Describe the analysis at evaluation $2-2g$ on $R$ and apply charge
conjugation to the equations, metrics and perturbation choices for
the positive evaluation used in the complex. In the splitting
\[
 S^+=E\oplus(E\otimes K^{-1}),\qquad
 \Psi=(\alpha,\beta),\qquad \deg_R E=0,
\]
$K^{-1}$ is the determinant of the two oriented complex lines tangent
to the fiber and normal to it. By a framing we mean the trivialization
of $E$ up to homotopy. At positive evaluation use the conjugate
framing throughout. The labels and the arrows of the complex keep
their original signs.

\begin{lemma}\label{lem:collar}
Fix the finite list of interval families, including vertex cylinders,
and a lower bound $-I$ for the Fredholm index before adding parameters
or dividing out translations. The regular data can be chosen so that
the following hold.
\begin{enumerate}
\item At every critical orbit the phase of $\alpha$ frames the
middle half of each marked collar and extends over the intervening
product slots. With these framings the structure on a slot is the
canonical one of the oriented surface planes.
\item On each solution of index at least $-I$ the two end framings
extend over each marked product through the trace.
\end{enumerate}
One can choose the positive families first. For a broken solution
use the assertion on each piece satisfying the bound.
\end{lemma}

\begin{proof}
Write the spatial collars as $[-T,T]_s\times R$, with a hyperbolic
metric of curvature $-1$ on $R$. They run through the whole trace
in the time direction. We will show that for each solution and
each collar some $|s_*|\le T/2$ has $|\alpha|>1/2$ throughout
$\{s_*\}\times R$ for all time. This suffices since the end phases
can be moved to the specified mark inside the middle half. No
continuous choice of $s_*$ over a parameter space is needed.

\paragraph{The product estimate.}
Use the energies of \cite[Proposition~4.5.2, Definition~4.5.4
and (4.16)--(4.19)]{KM}. Let $a$ be the twisting connection on
$E$ and $C$ the determinant connection of the two plane fields.
On a product with flat base, over complete fibers, the analytic
energy is the integral of
\[
 e=|F_a|^2+|\nabla_a\alpha|^2+
       |\nabla_{C\otimes a}\beta|^2+\tfrac14(|\Psi|^2-1)^2 .
\]
Indeed $F_C=i\omega_R$, the scalar curvature is $-2$, and the
cross term with $F_a$ integrates to zero by the degree. Elsewhere
the negative part of the energy density is at most the scalar
curvature squared divided by sixteen.

We also need a hyperbolic metric varying in one base coordinate
$u$ by $g(u/B)$ for $B\ge1$, over length $O(B)$, in a compact
smooth family of paths. Use diagonal derivatives in $e$. On such
a region $\Omega$ we have
\begin{equation}\label{eq:slow}
 E^{\mathrm{an}}(\Omega)\ \ge\
 \tfrac12\int_\Omega e-c B^{-2}\operatorname{vol}(\Omega).
\end{equation}
In adapted orthonormal frames the second fundamental form, hence
the off-diagonal term of the spinor connection, is $O(B^{-1})$.
The vertical connection on a fiber is Levi-Civita, the base
connection is flat and the remaining curvature components of $C$
are $O(B^{-1})$. The scalar curvature is $-2+O(B^{-2})$ by the
Gauss equation and the normal curvature formula. Its error terms
involve two first derivatives or one second derivative in the base.
Use a quarter of $|F_a|^2$ for the remaining curvature cross terms
and a quarter of the diagonal derivative squares for the
off-diagonal connection. The error is at most
$cB^{-2}(1+|\Psi|^2)$, which gives \eqref{eq:slow} on using part
of the potential square.

Between consecutive collars join the two prescribed metrics by
$ds^2+g(s/M)$, constant near either end. Hyperbolic paths can be
obtained by interpolating metrics and uniformizing. Applying
\eqref{eq:slow} on the product with a time circle of length one
costs $O(1/M)$ per slot. For static configurations the cylinder
identity thus gives
\[
 \int_{\text{collars and slots}} e
 \le c(1+\|\operatorname{grad}\mathcal L\|_2^2),
\]
where $\mathcal L$ is the unperturbed functional. The same bound
controls the curvature and covariant derivative squares and the
fourth power of the spinor on the fixed complement.

The only static solution on $\mathbb R_s\times R$ of finite
integral of $e$ is the vacuum $(1,0)$ with trivial twisting
connection, up to gauge. In fact translates towards either end
converge locally up to gauge to the vacuum. Their limiting energy
is zero, so both components are parallel, their squared norms sum
to one and the curvature of $C$ excludes a nonzero second component.
Here and below, on bounded interior boxes one has smooth compactness
for the unperturbed equation by abelian Coulomb gauge and interior
estimates \cite[Chapter~5]{KM}. The bounds are on curvature and
covariant derivative in $L^2$ and spinor in $L^4$. The scalar
inequality from the Dirac square bounds the spinor on smaller
boxes, and the connection equation and elliptic estimates then
give higher bounds. Apply the energy identity on a truncated
spatial cylinder times the unit time circle. The curvature wedge
square vanishes in temporal gauge and the boundary Dirac terms
tend to zero. The mean curvature is zero. This proves that the
entire static energy vanishes.

If a critical point had $|\alpha|\le1/2$ anywhere between consecutive
middle slices for arbitrarily large $M,T$, translation there would
give just such a finite-energy static solution on the complete
product. The distance to the core tends to infinity and the metric
limits to a constant product. This contradiction lets us fix $M$
large and then increase $T$. The same argument gives uniform local
smooth convergence to the vacuum deep in the constant bands. At
each fixed pair of lengths use compactness at zero perturbation
\cite[Theorem~10.7.1, Corollary~10.7.4 and Lemma~10.7.5]{KM}.
Choose the small exact perturbations uniformly over the structures
at those lengths. The static estimate absorbs the squared tame
bound $c_T\varepsilon^2(1+\|\Psi\|_2^2)$, so only finitely many
structures occur. We can require closeness to the unperturbed
critical set even in global Sobolev norms of increasing finite
orders, Hessian errors $o(1)$ from $L^2_1$ to $L^2$, and perturbing
functions bounded by one. This proves the first assertion.

\paragraph{A reference problem at bounded index.}
For the unperturbed topological energy evaluated at the actual ends
we claim
\begin{equation}\label{eq:top-bound}
 E^{\mathrm{top}}\le c_I(1+\sqrt T)\qquad
           \text{if }\operatorname{ind}\ge-I.
\end{equation}
At fixed ends $E^{\mathrm{top}}+4\pi^2\operatorname{ind}$ is
independent of the relative class by the proof of
\cite[Proposition~24.6.5]{KM}. The closed index formula and gluing
give the same identity for a change of absolute extension. The
perturbing function contributes only endpoint constants. Thus on
any sequence of extendible ends it suffices to find, after passage
to a subsequence, a reference extension with energy $O(1+\sqrt T)$
and bounded index in absolute value. For this comparison we may
fix all lengths in the time direction.

Trivialize by the phase on the deep collars. The connection
difference from the vacuum is bounded in $L^2$ there by the bound
on $\nabla_a\alpha$ and the lower bound for $|\alpha|$. The same
holds for the curvature difference. The surface connection on
$K^{-1}$ has no parallel sections, so its spectral gap and local
closeness to the vacuum bound $\beta$ in $L^2$. The potential
square now bounds $|\alpha|-1$ in $L^2$. On the fixed complement
completed by half-infinite collars, pass to a subsequence converging
in local gauges. The bundle data stabilize on a fixed truncation
by curvature control and finiteness of the torsion subgroup.
The phase trivializations on the truncating slices converge too,
so the framed end data stabilize. The intervening bands already
have trivializations.

Choose one extension with these end identifications. On a long
band its twisting line is trivial by fiber degree. Deform each
end identification there to be independent of $s$ except for
transitions in fixed strips, by retracting the band to one slice.
The two identifications need not be homotopic. First truncate the
ends to the vacuum outside fixed compact sets. Use a connection
on the long band pulled back from $R$ times the time interval,
interpolating the two connections in the chosen identifications.
Its curvature wedge square vanishes. On the remaining fixed part
use bounded smooth connections. The boundary Dirac terms vanish
on the vacuum part. Returning to the actual ends costs $O(1+\sqrt T)$
by transgression \cite[(4.17)]{KM}. The connection difference is
bounded in $L^2$ while each curvature has $L^2$ norm $O(1+\sqrt T)$.
In the Dirac term the spinor norm has the latter bound and its
covariant derivative has bounded $L^2$ norm.

We justify the bound on the reference index without assuming a
uniform gap for the actual end Hessians. On the complete product
the extended vacuum Hessian $\mathcal D$ satisfies
\[
             \|v\|_{L^2_1}\le c\|\mathcal D v\|_2
\]
for compactly supported variations. Lift to the product with a
unit time circle, using the scalar gauge variable as temporal
component. Subtract the infinitesimal gauge of the imaginary part
of the first spinor variation. For the resulting variation $w$ the
quadratic energy identity controls its $L^2$ norm. Indeed the real
part of the first variation is controlled by the potential, the
connection by the imaginary part of its coupled derivative and
the second variation by the surface gap. The equation part is
unchanged. For $v=w+d_u f$, with $d_u$ the infinitesimal action
at the vacuum $u$, the gauge equation gives
\[
 \|d_u f\|_2^2\le \|d_u^*v\|_2\|f\|_2+
                  \|w\|_2\|d_u f\|_2,\qquad
 \|f\|_2\le c\|d_u f\|_2 .
\]
The second inequality uses the unit spinor. Ellipticity gives the
derivative bound.

The limiting self-adjoint Hessian on the completed complement
satisfies the same estimate up to a compact-region $L^2$ error,
by cutting off on the tails. Local Rellich compactness and the
adjoint estimate make it Fredholm. Add a positive finite-rank
smoothing operator $B$ supported in a compact set to make it
invertible, by approximating the kernel projection with truncated
kernel vectors. Use this same correction on the long closed ends.
The corrected operators are uniformly invertible along our
subsequence. Otherwise a sequence of approximate null vectors of
unit norm limits locally to zero, whereas the tail estimate
prevents mass escaping down the bands. The cutoff derivatives are
supported in fixed deep strips and the $o(1)$ Hessian perturbations
are absorbed in that estimate.

Truncate the limiting coefficients to the vacuum sufficiently
far out and join by the product. With $B$ these operators are
invertible for all sufficiently large real lengths by the same
argument. The interpolation to the corrected actual operators has
zero spectral flow, since on a fixed truncation the coefficients
converge and on the tails the difference can be made smaller than
the uniform inverse bound permits. With truncated, corrected ends
the reference problem varies by Fredholm homotopy as the length
varies \cite[\S\S14.2--14.4, 17.1 and 24.4]{KM}. Equivalently use
the spectral boundary projections of the corrected end operators.
Its index is constant. At each actual invertible end $\mathcal D_T$
removing $B$ changes this index by at most $\operatorname{rank}B$.
The crossings along linear addition of $B$ are positive and are
counted by the eigenvalues of
$B^{1/2}\mathcal D_T^{-1}B^{1/2}$ on the finite-dimensional range.
This proves the reference index bound and \eqref{eq:top-bound}.

\paragraph{Metrics and regularizations on the parameter faces.}
It remains to control the energy on the spatial collars through
all time. Put $A=\sqrt T$. On a marked strip in a compact trace
piece take normalized time $\tau$ in a bounded interval and metric
\[
                 ds^2+A^{2\lambda(\tau)}d\tau^2+g(\tau).
\]
The hyperbolic path $g$ is constant near both ends. The function
$\lambda$ is zero there, takes values in $[0,1]$ and equals one
near the support of $g'$. In actual time $dt=A^\lambda d\tau$,
\eqref{eq:slow} costs $O(T/A)$, since where only the time scale
changes the metric is a product. In fixed-width spatial buffers
outside the long strip replace $\lambda$ by $\chi(s)\lambda$,
with $\chi$ falling smoothly from one to zero. The volume is $O(A)$
and scalar curvature is $O(1+\log^2 A)$. Indeed derivatives of the
logarithm of the time scale in orthonormal frames cost $O(\log A)$
and a second derivative costs at most $O(1+\log^2 A)$. The loss
therefore is $O(A(1+\log^4 A))$. The surgery regions remain in
compact families on the original scale.

Choose the common product first on the positive lattice of
Lemma~\ref{lem:ordinary-cube}. Its time cuts are horizontal on the
marked bands, so these metrics already have the required form.
Keep the extra sphere data for the extended positive lattice.
Only Boolean intervals of this lattice need the framing assertion.
For the other families prescribe products of shorter families and
an actual time cylinder above a threshold in each neck length.
Use increasing thresholds with dimension, independent of $T$ in
normalized coordinates. At a multiple break the two instructions
agree, since each other long neck is above the shorter threshold.
Deleting zero cuts gives the same prescriptions on identified
faces. Recursion decomposes every metric into boundedly many
compact models and product time cylinders of arbitrary lengths.

On the remaining compact parameter cells extend in increasing
dimension. Increasing reparametrizations that are translations on
end collars identify the normalized time intervals with a common
one. Their positive length densities extend by convex interpolation.
Pull the prescribed pair $(g,\lambda)$ into a parameter collar.
Keeping $g$ fixed, deform $\lambda$ to a common profile equal to
one outside slightly shortened constant end collars. Now deform
the paths to one path with the same ends by interpolation and
uniformization, retaining this profile. This fills the cell with
the support condition intact. Near a threshold continue the
product formula a short distance and flatten the speed before
interpolating. The constructions agree at intersections by the
product formula. Extend the exterior metrics by positive
interpolation relative to the fixed charts. All extensions precede
the introduction of $A$ and have bounded derivatives in normalized
coordinates. The surface metrics at the two ends may differ.

At fixed lengths take small exact tame perturbations as in
\cite[\S\S11.6, 12 and Proposition~24.4.10]{KM}. We detail the
relative choice because errors on arbitrarily long time cylinders
must be controlled. For perturbations take a threshold $Q$ more
than three above the metric threshold and all shorter perturbation
thresholds, sufficiently large for the regular glued ends in
dimensions zero and one. Write $P_0$ for the fixed external end
cutoffs. If any neck length $\ell_j>Q-1$, let $P$ be the inherited
perturbation, using the vertex gradient on the inserted cylinder.
The overlap prescriptions agree. With $\rho$ zero through $Q-1$
and one from $Q$ on, use
\[
 P_0+\left(1-\prod_j(1-\rho(\ell_j))\right)(P-P_0),
\]
using $P_0$ alone when the factor vanishes. This descends on
deleting zero cuts. Extend relative tests from the common finite
faces. On every long middle the scalar factors are constant in
time, so the perturbation is still the gradient of a fixed small
functional there, possibly zero. The time transitions are confined
to bounded junction strips.

For relative transversality add gradients of cylinder functions
with time bumps on external product collars and with cutoffs in
the free parameters. The integration by parts in
\cite[Lemma~15.1.4]{KM}, applied to compactly supported gauge
variations, puts a universal cokernel element orthogonal to the
infinitesimal gauge directions on each slice. The spinor cannot
vanish identically on a slice by cylinder uniqueness and the
irreducible end. Apply \cite[Proposition~11.2.1]{KM} to the orbit
and a transverse direction. The tests separate that direction,
so time localization forces the element to vanish on the testing
collar. Continue across product collars by \cite[Lemma~7.1.3]{KM}
with bounded lower order slice derivative, and in unperturbed
interiors by the ball argument of \cite[Proposition~7.1.4]{KM}.
The inherited internal collars occur at ordered separating cuts,
so one crosses their whole slices successively. This proves the
relative regularity assertion with the fixed products, subject
to arbitrarily small open bounds at each $T$.

\paragraph{Averaging over the spatial coordinate.}
On each product time cylinder in temporal gauge write $K$ for the
integral of $|\dot\gamma|^2$ in the configuration space metric.
The exact gradient identity gives topological energy $2K$ up to
bounded endpoint terms, including at infinite ends. On the compact
pieces the squared equation error can be absorbed by one plus half
the positive terms in the analytic estimate. Indeed the tame bound
is linear in the spinor $L^2$ norm and the potential controls its
fourth power. At fixed $T$ the volume here is bounded. Use
\eqref{eq:top-bound}, cancel the internal boundary terms and sum.
The total kinetic integral on the cylinders plus the integrals of
$e$ on the long bands of the compact pieces is bounded by
\begin{equation}\label{eq:collar-budget}
 c\bigl(1+\sqrt T+T/A+A(1+\log^4 A)\bigr)
             =O\bigl(\sqrt T(1+\log^4 T)\bigr).
\end{equation}
In particular there is no error proportional to the intervening
time lengths.

Absorb very short cylinders into compact pieces. Subdivide the
others into windows $J$ of length between one and two. The static
inequality on each slice gives $\int_J e\le c(1+K(J))$ on the
bands. Bound the unperturbed gradient by the time derivative and
the perturbation, absorbing the squared perturbation as above.
The temporal terms are controlled by $K(J)$. Thus we can add to
the left side of \eqref{eq:collar-budget} the integrals of $e$
on all windows with $K(J)>1$ without changing its order.

Average this enlarged integral over centers $s_*$ in the middle
half of a spatial collar, restricting to $|s-s_*|<T^{1/4}$.
For some center it is $O(T^{-1/4}(1+\log^4 T))$, which tends to
zero. If there were a point with $|\alpha|\le1/2$ on this slice,
translate it to the origin in space and actual time. On every
bounded time interval the integral of $e$ in this band is bounded
uniformly, since only boundedly many windows with $K(J)\le1$
meet it. The limiting metric is a constant product.

For the compactness here one can first freeze each offending $T$
and take perturbations to zero on a box about the bad point, with
a larger window for interior estimates. At fixed $T$ the window
bounds are finite also off the bands by the positive terms of
the energy estimate. There are boundedly many junctions and the
intervening time translations see only products. The unblown
compactness argument of \cite[Theorems~10.7.1 and 24.5.2]{KM}
gives an unperturbed solution retaining the point and the local
bounds, if arbitrarily small perturbations violate the conclusion.
Condition (24.26) there is unnecessary for this unblown conclusion.
Now take increasing boxes as $T$ grows and use ordinary interior
compactness. This order of limits needs no uniform tame constant.

In the limit the temporal curvature and covariant time derivative
vanish, by the small kinetic integral on the cylinders and the
small integral of $e$ on the compact pieces. The off-diagonal
connection error tends to zero in actual time. The limit is static
in temporal gauge. Its integral of $e$ over a unit time interval
is bounded independently of the spatial window, so exhaustion
gives finite static energy on $\mathbb R\times R$. It is the
vacuum, contradicting the value at the origin. This proves the
second assertion.
\end{proof}

\subsection{Formal transport across the marked traces}

Return to the connector, leaving spare slots at both ends.
Insert the same marks at every vertex, including positions at
which a slot is unused. A comparison
word still counts as one event. The following choice makes the
markings compatible with all faces. Factor the gluing at $v$ into
successive product transports $A(v,j)$, putting the initial gluing
in the first empty slot. Write $A'(v,j)$ for the transports after
the surgeries in their natural output coordinates. If $B_0,B_m$ are
the prescribed end identifications for an arrow $v\to v'$, set
\[
 B_j=A(v',j)B_{j-1}A'(v,j)^{-1}.
\]
The last map agrees with $B_m$ by the total gluing relation.
Absorb any terminal isotopy in the last empty slot, relative to the
trace collars. The changes for distinct coordinates have disjoint
supports. The marked identifications thus commute, including on
a slot receiving a letter in another direction. In the normal plane
to a marked section, smoothing corners rotates the two normal
coordinates independently of the surface variable. This preserves
the distinguished framing.

\begin{lemma}\label{lem:transport}
Suppose the drill $X_D$ is connected with $H_2(X_D)=0$ and free
first homology, as holds for a full list. At each vertex $v$ let
$\Lambda_v$ consist of the $\operatorname{Spin}^c$ structures
on the closure framed at the marked sections whose restrictions
to the connector slots and the auxiliary product are the canonical
surface-plane structures relative to these framings. Then
$\Lambda_v$ is an affine set over $H_1(X_D;\mathbb Z)$ and
contains all classes with nonzero vertex homology. For any interval the pairs in
$\Lambda_v\times\Lambda_{v'}$ extending over the framed trace
are the graph of an affine bijection with linear part the identity.
These bijections commute around squares, including squares with
zero homology at an intermediate vertex. Every cut piece of an
interval or vertex cylinder has second homology generated by the
section.
\end{lemma}

\begin{proof}
All homology groups in this calculation are integral. Move the
temporary product handles into the auxiliary surface. Write $Y=X_D$
for the underlying drilled manifold, with the integer sutures
of this vertex, and write its preclosure as
$Z=Y\cup_{\partial F\times I}(F\times I)$. Here $F$ is connected.
In Mayer--Vietoris the kernel of the annulus map on first homology is
generated by the oriented sum of the boundary circles of $F$. This is
the kernel on the $F$ side, and the sum bounds on the $Y$ side by
the suture condition. Since $H_2(Y)=0$, we obtain $H_2(Z)=\mathbb Z[R]$
and $H_1(Y)\hookrightarrow H_1(Z)$. Excision and the pair sequence
give
\[
 H_1(Z)/H_1(Y)\cong H_1(F,\partial F)\cong H^1(F).
\]
The last map evaluates a difference of relative structures on the
annuli $c\times I$ for loops $c$ in $F$.

To construct an element of $\Lambda_v$, start with any absolute
structure on $Z$. Tensor by a line with prescribed degree on the
primitive generator $[R]$ to attain the required even determinant
evaluation. Identify the resulting end structures with the fixed
models. Relative changes lie in $H^2(Z,\partial Z)=H_1(Z)$, and
their restrictions to the auxiliary product give the surjection to
$H^1(F)$ above. Correct that restriction. The remaining freedom is
precisely $H_1(Y)$.

By Lemma~\ref{lem:collar} the critical orbits have canonical connector
restriction and the vertex differential preserves the framed class
on $Z$. To test a supporting class on $Z$ choose generators of
$H_1(F)$ represented by interior simple loops nonseparating in both
closed ends. Use the handle generators and band sum each required
boundary generator with a handle generator. The resulting loop meets
its handle dual once, and the old generators are recovered by
subtraction. Test one loop $c$ at a time. Change the gluing to
identify its two parametrized annuli by the identity. Such a gluing
exists by cutting along the nonseparating annuli. Realize the change
in the connector by successive nonseparating twists and inverse
comparisons. Include these finitely many comparisons in the collar
choices, keeping the original starting data and the marks on either
side of $Z$. Each twist is an extremal isomorphism by
\cite[Proposition~2.11]{LY}, since the third resolution compresses
the fiber. It preserves the relative structure on $Z$ by the product
trace there, so its inverse preserves it as well. The class still
supports homology at the new gluing.

Close $c\times I$ through the connector to a torus. In the canonical
model the determinant has degree zero there, as the tangent field
of $c$ extends around the torus. The actual evaluation differs by
twice the relative line evaluation on $c\times I$, since the connector
is canonical. Torus adjunction \cite[Axiom~A1-4, pp.~212, 215]{LY}
gives zero on a supporting class. All the relative evaluations
vanish, as required. These auxiliary comparisons test vertex support
only.

For an interval with $r$ active bypasses retain their bands on the
incoming sutured side and the recovered product bands on the outgoing
side. Removing these $r$ bands from $F$ leaves the same connected
auxiliary surface $F_0$ on both sides. Each attaching knot passes
once through its own band. Complete a transverse arc there to a loop
using $F_0$. These loops together with a basis of $H_1(F_0)$ form a
basis of $H_1(F)$, and the attaching classes evaluate on the extra
loops by a signed identity matrix and on $H_1(F_0)$ by zero. Thus for
the cut preclosure trace $W$ the handle sequence gives
\[
 H_2(W)=\mathbb Z[R],\qquad
 0\longrightarrow H_1(Y)\longrightarrow H_1(W)
 \longrightarrow H^1(F_0)\longrightarrow0 .
\]
The two inclusions of core cycles agree since the modifications are
in the boundary collar.

The prescribed end structures and vertical models give boundary
data on $W$. An absolute reference structure exists, since $H_2(W)$
is free and hence $H^3(W)$ has no two-torsion to support the
Bockstein of $w_2$. If $u$ is the Chern class of the boundary
difference line, extension is equivalent to the vanishing of
$\delta u\in H^3(W,\partial W)=H_1(W)$. On each
$c\times I\times I$ for $c\subset F_0$ the prescribed boundary model
extends by the surface and square planes. Hence the obstruction
pairs trivially with all these products and lies in $H_1(Y)$.
Changing the output by a core cycle adds its image to the obstruction,
and changing the input has the opposite effect. This proves the
affine bijection.

A connector piece with a twist about $a$ has $H_2=\mathbb Z[R]$ and
$H_1=H_1(R)/\langle a\rangle$. Loops disjoint from $a$ span its
intersection annihilator, by cutting along $a$. The products over
these loops therefore test the whole obstruction and show that the
canonical models extend. On idle pieces use products. Gluing the
framed extensions proves existence on the interval, and restriction
to the cut pieces proves the asserted necessity. Either order of a
square gives an extension on the same trace. Uniqueness of the output
proves commutation.
\end{proof}

\subsection{The relative index with multiplicities retained}

We identify the affine sets of Lemma~\ref{lem:transport} using the
tree $0\to +\leftarrow b\to -$ in each coordinate. On the positive
homology the differences of these labels are the drilled differences.
Indeed translation by $z\in H_1(X_D)$ changes a doubled evaluation
by twice the intersection of the test with $z$, and the positive
comparisons of Lemma~\ref{lem:ordinary-cube} carry the tests by
products. The tests span the rational dual by Lemma~\ref{lem:domains}
and the group is free.

Suppose some vertex with position $0$ in direction $i$ supports
homology. On this vertex the difference between the two incoming
detour evaluations is constant on the entire affine set, since the
two restrictions to the core agree. Evaluate it on one supporting
class using Lemma~\ref{lem:shift}. The difference is $-2a_i(S)$,
regardless of whether the bypass map on that class is nonzero.
The selected surface of each sign extends by a product on its own
trace and the comparison words preserve the output evaluations.
Thus the fourth edge acts in the tree coordinates by translation
by $-m_i$. Square commutation carries this calculation to the other
positions. If no such vertex supports homology, no term crossing
that edge survives vertex transfer, since it must start in position
$0$ in that coordinate. In a comparison with two layers it suffices
to calibrate on either supporting layer and pass to the common
quotient by the squares. If neither layer has such support the same
vanishing argument applies.

\begin{lemma}\label{lem:degree}
Adjoin a lift $w\in\mathbb Z^D$ at every vertex and let a term of
exponent $u$ run from $w$ to $w+u$. For $L=2g-2$ the splittings of
Lemma~\ref{lem:eliminate} can be chosen once, independently of the
lift, so that every monomial of the transferred differential raises
degree by one modulo $L$. The inclusion and projection on the reduced
models have degree zero and the corresponding homotopies have degree
minus one wherever the endpoint potentials are defined.
\end{lemma}

\begin{proof}
Use the real Fredholm index before adding parameters or dividing by
time translation. Fix framed end structures, representatives with
their identifications, and invertible gauge-fixed asymptotic
operators. Two framed extensions with the same data differ on each
cut piece $W_0$ by the line of Clifford intertwiners trivialized on
its entire boundary. Its class lies in
\[
 H^2(W_0,\partial W_0;\mathbb Z)\cong H_2(W_0;\mathbb Z).
\]
Straighten the matching homotopies in corner collars. A generic
section fixed to one there and at the ends shows that the difference
after gluing is represented by the sum of these relative classes
extended by zero. This includes changes of relative end gauges.
For the resulting relative line class $u$ the index difference is
\[
 \langle c_1(S^+)u+u^2,[W,\partial W]\rangle .
\]
Indeed glue both problems to the same reversed one with complementary
spectral boundary conditions, and substitute $c_1(S^+)+2u$ in the
closed dimension formula
\cite[\S\S14.2--14.4, 24.4 and Lemma~27.1.1]{KM}.
For end gauges compare also \cite[Lemma~14.4.6]{KM}. By
Lemma~\ref{lem:transport} each dual cycle is a sum of sections.
They have zero mutual and self-intersections by pushing in the product
collars, and their determinant evaluations are multiples of $L$.
The index is therefore unique modulo $L$.

For every framed vertex class in use, including acyclic ones, choose
a reference end with that framing. No critical point is needed at a
formal reference. Take a connection and spinor and make the
self-adjoint extended asymptotic operator invertible by a finite-rank
smoothing shift on its kernel. Interpolate to this operator in an
end collar. The spectral subspaces at a matched end are complementary,
giving the same index additivity. For an orbit $x$ at $v$ let
$m_v(x)$ be the index modulo $L$ of a cylinder from its reference
to $x$. Such a cylinder class exists by equality of the framed
structures. The vertex differential preserves these structures by
Lemma~\ref{lem:collar} and increases $m_v$ by one, accounting for
the translation parameter. Split within every framed structure and
this relative degree. In particular $h_0$ of Lemma~\ref{lem:eliminate}
lowers $m_v$ by one, even outside $\Lambda_v$.

For a transported pair $\lambda\in\Lambda_v$,
$\lambda'\in\Lambda_{v'}$, let $c(v,v';\lambda)$ be the index
between its references. These indices add along an interval and
give the same sum around either side of a square by framed uniqueness
on the entire trace. On the graph of triples $(v,\lambda,w)$ use the
affine transport and increase $w_i$ by one just on $0\to -$ in
direction $i$. Assign each forward arrow increment $1-c(v,v';\lambda)$
and each formal reverse the negative increment. These increments
define a potential $b$ modulo $L$ on each component. Indeed the
underlying graph in each factor is a circle. A closed path on the
lift has zero winding in each factor by the integer vector $w$,
even if the meridians are dependent. Interchanges in distinct factors
and backtracking therefore reduce its projection to the constant
path. These reductions lift by the commuting bijections and preserve
the total increment. Set the degree to $m_v(x)+b(v,\lambda,w)$ in
these classes. No potential is required outside $\Lambda_v$.

Consider a summand of the vertex transfer with $k$ successive
intervals changing $r_1,\ldots,r_k$ positions and with $k-1$
intervening entries of $h_0$. At each such entry the two orbits are
in the same framed class. Insert a formal cylinder between them.
Its index is the difference of their vertex degrees, hence $-1$
modulo $L$. This step asserts existence of a relative class only.
Glue the actual framed solution classes and these formal cylinders
before applying Lemma~\ref{lem:transport}. The two surviving ends
belong to the affine sets, so they must be related by the transport
of the whole interval, even when an intermediate orbit lies outside
those sets. For $r=\sum_j r_j$ the index is
\[
 \sum_{j=1}^k(1-r_j)-(k-1)=1-r
 \equiv -m_v(x)+c(v,v';\lambda)+m_{v'}(y)\pmod L.
\]
Here $r_j-1$ is the parameter dimension of the $j$th interval.
Adding the potential difference $r-c(v,v';\lambda)$ gives degree
one. In a comparison with one extra event and $r$ ordinary changes
the same sum is $-r$. Assigning the extra event increment minus
its reference index therefore gives degree zero when the extra
transports admit compatible potentials, as verified in
Lemma~\ref{lem:graded-cap}.

The whole block $U$ from $b$ to $-$ in Lemma~\ref{lem:eliminate}
has degree one. Each term of its triangular inverse has degree
minus one, since the first inverse has this degree and every further
factor pairs one forward block with one inverse. Thus the correction
$B_+U^{-1}A_-$ has degree one monomial by monomial, and the two
block substitutions have degree zero. Split the positive differential
within the affine labels and the total cyclic degree. Translation of
$w$ changes the potential by a constant on each connected positive
label, since the increments on its tree are independent of $w$.
The same splitting consequently works at all lifts, just as at the
vertices. Each state line is homogeneous. In
\eqref{eq:positive-transfer} the degree of $h$ is minus one and
that of $E$ is one. The maps $a,p$ have degree zero. Hence $J(t)$
has degree zero and $d_D(t)$ has degree one term by term.
The finite filtration of Lemma~\ref{lem:eliminate} justifies these
formulas without a completion. For a composite of transfers and
comparisons, glue through any acyclic intermediate classes by the
same formal-cylinder calculation before comparing the endpoint
potentials.
\end{proof}

\subsection{Factoring a nonnegative domain}

To apply the lifted grading we need to prescribe the entire domain
between two states. Different domains with the same endpoints may
give different lifts.

\begin{lemma}\label{lem:factor}
Let $A$ be a nonzero nonnegative integral domain from $x$ to $y$
in a nice admissible balanced diagram. There are states
$x=x_0,x_1,\ldots,x_r=y$ and empty embedded bigons or rectangles
$W_j:x_{j-1}\to x_j$ with
\[
                         A=\sum_{j=1}^r W_j .
\]
The states are distinct and $r$ is the Maslov index of $A$.
\end{lemma}

\begin{proof}
Use oriented crossing charts with the $\alpha$ arcs horizontal.
Writing the four coefficients by sector, we have
\begin{equation}\label{eq:tile-corner}
 A_{\mathrm{NE}}+A_{\mathrm{SW}}-A_{\mathrm{NW}}-A_{\mathrm{SE}}
                       =\mathbf 1_x-\mathbf 1_y .
\end{equation}
This equation is unchanged by reversing both axes. If its left
side vanishes everywhere, the jump across each attaching circle
is constant, so the domain is periodic. Admissibility therefore
gives $x\ne y$.

\smallskip
\noindent\emph{Developing the tiles.}
First, each side of each attaching circle has an edge facing an
exterior region. Indeed, cut along the $\alpha$ circles and suppose
that only interior tiles meet a boundary copy $B$ of one of them.
Every $\beta$ edge of a tile incident to $B$ has an endpoint on
$B$, since the tile has at most four alternating sides. Across that
edge the next tile also has a side on $B$. Thus these tiles fill a
component of the cut surface, as one sees by taking paths transverse
to the $\beta$ arcs away from their endpoints. This component misses
$\partial\Sigma$, contrary to balance. Interchanging the families
proves the other assertion.

Separate the sides and corners of each tile before gluing. Give each
edge length one and parametrize a square by a unit square and a
bigon by the quotient of a unit square by the half-turn about its
center. The quotient has two right-angle corners and a cone point
of angle $\pi$. Use the same parametrizations at every occurrence,
with $\alpha$ horizontal and with the prescribed edge identifications.
Develop a rectangle
\[
             F:R=[0,w]\times[0,h]\longrightarrow\Sigma
\]
of positive integral side lengths by mapping each unit square to
a tile, using the full square followed by the quotient in the bigon
case. Continue straight across common edges into the adjacent
sectors. Require every tile used to have positive coefficient in
$A$. At this stage a tile may occur more often than its coefficient.
Every horizontal or vertical grid segment is injective. It runs in
one direction along a single circle with positive tiles along one
whole side, so by the exterior edge assertion it cannot make a full
turn. In particular $w$ and $h$ are bounded.

At a lattice vertex, even on the boundary, the images of the two
directed axes give a frame at the crossing. There are two possible
frames, related by simultaneous reversal. Read all four sector
coefficients in this frame, including those outside $R$. Write
$d_{s,t}$ for the coefficient in the cell with lower left corner
$(s,t)$, using the adjacent sector for a cell just outside $R$.
The readings agree at the two ends of a common edge.

We describe how to continue an identification of two points of
$R$ with the same image. Aligning their parametrizations gives an
integral translation or a half-turn
\[
                         g(s,t)=(a-s,b-t),\qquad a,b\in\mathbb Z .
\]
Indeed the colors distinguish the axes and orientation permits
only simultaneous reversal. Inside a bigon one can choose either
lift, and at a cone point one aligns the two squares at their
centers. On an edge use its directed tangent and the orientation,
and at a vertex use the two frames. This works even when the two
pieces lie on opposite sides of the image edge. Then
\[
                   F(gz)=F(z)\qquad(z\in R\cap g^{-1}R).
\]
To see this, the overlap is a rectangle with integral endpoints,
possibly a segment or a point. A directed edge determines the
frame at its next crossing, and a corner with its frame determines
the parametrization on each incident square present, also for a
bigon. Thus the agreement propagates over the grid of the overlap.
The frames correspond under $g$, so \emph{outside} sector readings
at matched vertices correspond as well. For a half-turn relating
distinct points the center lies in the overlap and must be a cone
preimage in a square interior. Otherwise the map is locally
injective there, whereas it identifies opposite points on the
segment between the two given points arbitrarily near its midpoint.

\smallskip
\noindent\emph{Finding the input corners.}
We seek a rectangle whose southwest and northeast corners map to
$x$, either to distinct points or to the same point with opposite
frames. Choose $p\in x\setminus y$ and make its northeast sector
positive by \eqref{eq:tile-corner}, reversing both axes if necessary.
Start at $p$ in this frame and maximize the area of the developed
rectangle. If all sectors just to the right were positive, we
could attach a column. Consecutive new squares agree along their
common edge since their sectors at its left endpoint determine
that edge. The same argument applies at the top. Thus
\[
             d_{i-1,h}=d_{w,j-1}=0,\qquad
             1\le i\le w,\quad 1\le j\le h .
\]
Sum \eqref{eq:tile-corner} over the lattice vertices of
$[i,w]\times[j,h]$, counting all occurrences. Telescoping gives
\[
                  B+C,\qquad B=d_{i-1,j-1}\ge1,\quad C=d_{w,h}\ge0 .
\]
There is a vertex in the box mapping to $x$. If any such vertex
gives the required pair with the origin, take their subrectangle.
Suppose otherwise. Then all these vertices map to $p$ in the
initial frame. Each such vertex $(a,b)$ gives a translation from
the origin, so $C=d_{w-a,h-b}\ge1$. Thus there are at least two.

They are strictly ordered in both coordinates together. Equality
in one coordinate is excluded by grid segment injectivity. A
difference $(s,-t)$ with $s,t>0$ would give by translation
\[
                    0=d_{w,j-1}=d_{w-s,j-1+t}>0 ,
\]
since $s\le w-i$ and $t\le h-j$. Let $v=(a,b)$ be the least
vertex in this order. Subtract $v$ from each later vertex. Each
result $(s,t)$ still maps to $p$ in the initial frame and has
positive coordinates. If $s<i$, translation to the origin gives
$0=d_{i-1,h}=d_{i-1-s,h-t}>0$. If $t<j$, it gives
$0=d_{w,j-1}=d_{w-s,j-1-t}>0$. Consequently all the translated
vertices lie in the smaller box $[i,w-a]\times[j,h-b]$.

This box retains at least all but one of the positive contributions
to the original sum, since $p\notin y$ and the translates are
distinct. It can only lose negative contributions. Its sum is
therefore at least $B+C-1$. But telescoping again gives
\[
        B+d_{w-a,h-b}-d_{i-1,h-b}-d_{w-a,j-1}\le B+C-2 ,
\]
since both subtracted cells are inside the original rectangle.
This proves existence of the required pair.

\smallskip
\noindent\emph{Removing identifications.}
Among all rectangles with the required input corners, allowing
the initial point and frame to vary, minimize lexicographically
\[
             \bigl(\text{number of distinct tiles in the image},w,h\bigr).
\]
The image is a union of whole closed tiles, so a proper subimage
improves the first entry. No interior vertex can map to $x$.
Otherwise cut off the southwest and northeast subrectangles
there. If neither has the required inputs, all three images and
frames agree, a contradiction. Either successful cut reduces the
width without adding tiles. A side already has its unique $x$
point at one endpoint and is injective. This excludes all other
occurrences of $x$, including at the two remaining corners.

There is no nontrivial translation identification. A zero
coordinate would contradict grid segment injectivity by continuation
to a grid line. For coordinates of the same sign the translation
or its inverse identifies the origin with a second occurrence of
its input in the same frame, which we have excluded. Otherwise
write the translation as $(a,-b)$ with $0<a\le w$ and $0<b\le h$.
If $a=w$, the vertical sides lie on the same $\beta$ circle with
the same direction, even if the overlap is just a vertex. Their
inputs must be its unique $x$ point with the same vertical tangent,
hence with the same frame. Likewise $b=h$ is impossible. Now
develop $[0,w-a]\times[0,h+b]$ by
\[
 (s,t)\longmapsto
 \begin{cases}
     F(s,t),&0\le t\le h,\\
     F(s+a,t-b),&h\le t\le h+b .
 \end{cases}
\]
The frames match along the seam by translation. The inputs and
their frames are unchanged, no tile is added and the width drops.

Consider a half-turn $g(s,t)=(a-s,b-t)$. Its center is interior,
so $0<a<2w$ and $0<b<2h$. If $a\le w$ and $b\le h$, the image
of the origin under $g$ must be the northeast corner by the
absence of further inputs. If $a\ge w$ and $b\ge h$, apply the
same argument to the northeast corner. Both cases give the central
half-turn of $R$.

In either mixed case, if the two inputs agree, their opposite
frames give the central half-turn on all of $R$. Composing with
$g$ gives an excluded nontrivial translation. For distinct inputs
suppose first $a>w$ and $b<h$. Develop $[0,a]\times[0,b]$ by
$F(s,t)$ for $s\le w$ and $F(a-s,b-t)$ for $s\ge w$. The frames
match along $s=w$, and the opposite corners give the original
southwest input with opposite frames. The image lies in
$F([0,w]\times[0,b])$, which misses the old northeast input.
This improves the first entry of the minimum. For $a<w$ and
$b>h$ use the same construction across $t=h$, with image in
$F([0,a]\times[0,h])$. Again it misses the old northeast input.

Hence $F$ is injective or its only identifications are those of
the central half-turn. In the latter case it embeds the quotient
disk, whose corners pair to give a bigon. The cone point is an
interior disk point. In either case the resulting embedded polygon
$W$ is empty.

\smallskip
\noindent\emph{Subtraction.}
Replace the input corners by the other corners to obtain a state
$x'$. For a rectangle the distinct inputs occupy distinct circles
of each family, and for a bigon the replacement is on the same
two circles. The characteristic domain of $W$ goes from $x$ to
$x'$ by \eqref{eq:tile-corner}. Subtract it \emph{once}, including
when the developed rectangle double covers the bigon. Every tile
used had positive coefficient, so $A-W$ is a nonnegative domain
from $x'$ to $y$ with smaller total multiplicity. Iteration gives
the asserted sum. A repeated state would give a nonzero nonnegative
periodic domain between its two occurrences. Finally, each empty
polygon has index one by the point measure formula of
Section~\ref{sec:diagrams}, and the index adds under concatenation.
\end{proof}

\begin{proposition}\label{prop:differential}
Let the diagram be nice and admissible with one mark in each
interior tile and no others. Take $L=2g-2$ larger than the number
of states plus one, and use the homogeneous splittings of
Lemma~\ref{lem:degree}. The differential $d_D(t)$ on the state lines is the
weighted Heegaard differential up to simultaneous transposition.
\end{proposition}

\begin{proof}
Consider a nonzero
term $t^u b_y$ in $d_D(t)b_x$. By Lemmas~\ref{lem:eliminate}
and~\ref{lem:domains}, $u$ specifies a nonzero nonnegative domain
from $x$ to $y$, or from $y$ to $x$ in the reversed convention.
Factor this very domain by Lemma~\ref{lem:factor}. Read the moves
in reverse order and direction in the latter convention. By
Lemma~\ref{lem:unit} each move occurs in the transfer with its
own monomial. Starting at $(x,w)$, increase the lift by the vector
of each successive move. The final lift is $(y,w+u)$ because the
domains sum to the prescribed domain.

By Lemma~\ref{lem:degree} the degree change is one modulo $L$
for each move and also for the original term. Hence the number
$r$ of moves satisfies $r\equiv1\pmod L$. The states are distinct,
so $0<r<L$ and $r=1$. Conversely every empty move occurs by
Lemma~\ref{lem:unit}. These are precisely the disk contributions
of \cite[Proposition 7.3 and Theorem 7.4]{Jnice}. Distinct domains
with common endpoints have distinct vectors by
Lemma~\ref{lem:domains}, even when their contributions cancel at
$t=1$. The common direction will be fixed in
Lemma~\ref{lem:orientation}.
\end{proof}
\section{Filling a subset of the marked strands}\label{sec:marked}

The sign of a bypass matters before filling. After filling, both bypasses
cancel against their own product bands. The two cancellations identify
their targets with the same object, but may induce different changes of
coordinates on the auxiliary surface. To use this observation on the
whole complex we must keep track of those changes, including the higher
components of the maps in the other directions.

We use the four positions $0,b,+,-$ before any cancellations. A
\emph{transverse} position records the choices in all directions except
the one under discussion. It can also include an extra operation, such
as a compression disjoint from the marked annuli. In formulas involving
complexes write $H_*$ for homology, to distinguish it from $H(X)$.
We use the following statement independently of the calculation of the
transferred differential.

\begin{proposition}\label{prop:cap}
For a finite collection of the systems of Section~\ref{sec:mixed}, the
data can be chosen so that setting $t_c=1$ gives a chain equivalence
\[
 Q_c:K_D(t_{D\setminus\{c\}},1_c)\longrightarrow
 K_{D\setminus\{c\}}(t_{D\setminus\{c\}}).
\]
The target uses the inherited closure data after filling the strand $c$.
The map is triangular in the other positions, respects their weights,
and preserves surface tests carried by products off the local operations.
Its restriction to the positive terminal position is the actual filling
map up to chain homotopy. Suppose a disjoint operation with matching
local data induces $F_D:K_D\to K'_D$ before filling and
$F_{D\setminus\{c\}}:K_{D\setminus\{c\}}\to K'_{D\setminus\{c\}}$
after filling. Writing $Q_c,Q'_c$ for the two filling maps, we have
\[
 Q'_c F_D\big|_{t_c=1}\simeq F_{D\setminus\{c\}} Q_c
 \colon K_D(t_{D\setminus\{c\}},1_c)
       \longrightarrow K'_{D\setminus\{c\}}(t_{D\setminus\{c\}}).
\]
The chain homotopy includes all transverse components.

At all parameters one, successive removal of all directions induces an
isomorphism
\[
 Q_D:H_*(K_D(1))\longrightarrow M(X)
\]
independent of the order, using the terminal closure identifications.
Here $K_\varnothing$ is the ordinary closure complex. No homological
condition on a meridian in an intermediate filling is required.
\end{proposition}

We first describe the projection used \emph{after} meridian surgery.
Then we prove that surgery followed by this projection is an
equivalence, by rotating the ordinary surgery triangle. Finally we
compare two orders of projection. We will also need the more precise
grading assertion in Lemma~\ref{lem:graded-cap}.

\subsection{Families over disjoint operations}\label{subsec:extra-events}

In a product of two-level graphs, fix the remaining directions and add
an arrow $f$ as an extra coordinate. Its matrix $\mathcal F$ includes
every interval that crosses this arrow. For a second disjoint operation
$g$, let $K$ include all intervals crossing both. With primes denoting
the opposite sides of the square, the differential equation gives
\begin{equation}\label{eq:extra-events}
 \delta\mathcal F=0,\qquad
 \mathcal G'\mathcal F+\mathcal F'\mathcal G=\delta K,\qquad
 \delta U=\partial_{\mathrm{out}}U+U\partial_{\mathrm{in}}.
\end{equation}
Here an arrow can be a block of surgeries. The formulas hold for a
continuation or identification cylinder and also for a merge along two
copies of the distinguished surface. We recall the details for merges,
since their input can be disconnected.

Use the ordered times of the events modulo translation, with an ordered
partition into successive blocks at a break. At a block of $r$ events
the dimension is $r-1$. Choose the broken data first, starting with
the shortest intervals. Near a broken stratum glue by one length for
each break. On product regions put the replacements in their assigned
time blocks and interpolate the unused time intervals by increasing
reparametrizations. These identifications restrict under further
subdivision, since the replacements have disjoint supports. For the
merge, replace the product near the two cuts by the distinguished surface
$R$ times the reconnection disk of \cite[\S3.2]{KMexc}. A change of
coordinates that acts by the same map of $R$ at both cuts acts by that
map times the identity on the disk. Thus the same identifications work
at all faces. Interpolate metrics relative to the collars of the faces
and extend the perturbations generically. For framed comparisons we
give the metric restrictions below.

Use the extremal summand on each component. The two sections in the
merge are homologous by transport along the disk. All other operations
retain a product section. Every component therefore has a nontorsion
end class and we can work with irreducibles. At a disconnected break the
fiber product uses the orbits on all components and one common gluing
length. For a fixed length the gluing on the separate components is the
ordinary cylindrical gluing on each. At an external end a nonconstant
trajectory on two components would have a free relative translation.
Only one component can change in a rigid unparametrized trajectory,
giving the tensor differential. These observations apply the boundary
count of \cite[\S\S2--4]{Bloom} to the complexes for disconnected
manifolds of \cite[\S\S2.5--2.6]{KMexc}. The auxiliary cuts of the
surgery triangle will only be used in its ordinary surgery lattice.

The merge is a chain equivalence on each diagonal by
\cite[Theorem~3.1 and its proof]{KMexc}. Its two input sections are
connected and nonseparating in distinct components and have the same
genus $g\ge2$. Its output sections are homologous. The integral
isomorphism gives the binary one by the multiplication-by-two exact
sequence on the free complexes. This argument uses a tensor product
for a disjoint union of \emph{closed} manifolds.

A triangular map with equivalences on the diagonal has a triangular
homotopy inverse. Contract its cone on the diagonal over $\mathbb{F}_2$, then
perturb by the strictly increasing terms. The resulting series is
finite, and the blocks of the contraction give the inverse and its two
homotopies. The construction works over the polynomial ring since the
transverse weights occur only in strictly increasing entries. It
restricts to each face if its diagonal choices do, since a path that
leaves a position cannot return. We can consequently use
\eqref{eq:extra-events} with a comparison traversed backwards by inserting
the two homotopies to the identity. This is useful for the comparisons
through $b$.

\subsection{Separating the capped direction}\label{subsec:slits}

Perform the boundary-framed surgery on a parallel of the meridian
deeper in the core than either bypass. Use its full matrix over the
four positions and all transverse directions. The annulus from the
parallel to the boundary now caps to a disk with one dividing interval.
The surface twist extends over this disk. For either sign of bypass,
straighten the two strands over the disk and slide the middle crossing
across the empty half-disk at the end of the attaching arc. The part
outside the added band then lies in a single signed region, and the
one passage over the band crosses each new dividing strand once.
This is the local cancellation in \cite[Lemma~3.6 and
Remark~3.7]{LYenh}. In particular it only uses the annular strip.
By \cite[Lemma~3.12 and its proof]{Li} the attaching knot moves onto
the end surface on the side of the complementary arc, with surgery
coefficient $-1$ in the surgery orientation. It has a dual passing
across the added band. The operation is now a surface twist followed
by its cancellation identification.

Here are the placements needed to carry out this cancellation in a
family. A neighborhood of the capped disk is a product band, with
the half-disks facing the two signed regions. Transfer it and the
bypass bands into the auxiliary product. Cut the rectangles of the
return band lengthwise between the inner and outer strips. On the
two ends, the inner rectangles straightened over the cap are the two
faces of that same product band. Keep the outer strips for the exterior.
Include the inner strips, the bypass bands, their duals and the local
pairing arcs in a connected subsurface $W\subset R$ with one boundary
component and genus at least three. To do so add bands on the free
intervals to join components and then distinct boundary circles, and
add spare genus, making identical additions at the two ends. Leave
a free collar of $\partial W$. Make this reservation before the
surgeries, using the matched trace curves and their duals in the
construction of Section~\ref{sec:mixed}. The end identifications can
then be made relative to the free collar. Distinct directions have
disjoint reservations. Only after capping do we use $W$ as part of a
product in the preclosure.

In the product patch move the two possible attaching knots into the
positive collar before the first marked section, using a change of
level tapered to the identity at its boundary. Keep the output
identifications, including those for the negative bypass. Put the
letters for $c$ first in the connector, one per slot, with an empty
slot beyond them. The passage to this order is justified below. Cut
at a free level just before the capped bypasses and in the empty slot
just after the letters. We call these two cuts the slits. Neither is a
marked section. Put the entire transport on $W$, including the initial
gluing there, in the slab between the slits. On the complement of $W$
put the transport outside this slab. Indeed the complementary piece is
a product on $W$, so its product determines the relative coordinates at
the two slits on $W$. Off $W$ use the product in the slab to do the
same. The coordinates agree on the free collar. Propagate them to
intermediate sections using the actual changes of marking, retaining
any terminal isotopy in an empty slot. The total transport is unchanged.

Closing the slab separately gives a mapping torus $D_v$ at each local
position $v$. Closing the complement gives a transverse closure $A_u$
at each transverse position $u$. The original capped closure $B_{u,v}$
is recovered by a merge. The two slit restrictions of an identification
agree in the stated coordinates. For a local operation follow the
unchanged complementary product on $W$ and for a transverse operation
follow the unchanged slab off $W$, using product representatives there.
Any endpoint isotopy can be placed on the operated side. In particular
the two separate identifications merge to the original one.

A local edge $e:v\to w$ acts on $D$ by its actual twists and
identifications. On $A$ it can still act by a diffeomorphism $g_e$
of $W$ relative to the boundary, extended over the product $W\times S^1$
and by the identity elsewhere. Similarly the transverse arrows can
act on $D$ off $W$. These maps on the unchanged parts are independent of
the other position. On the tree $0\to +\leftarrow b\to -$ choose
$T_+=1$ and $T_wg_e=T_v$. Use $T_v$ simultaneously on both sides of
the slits and undo it at the merge. This replaces $g_e$ by
$T_wg_eT_v^{-1}$, making the three tree cylinders identities and
leaving a single return map $g$ on $0\to -$. We have used actual
representatives throughout. We must still account for $g$.

Let $E$ denote the system on the disjoint unions $A_u\sqcup D_v$.
By Section~\ref{subsec:extra-events} the merge gives a triangular
equivalence
\[
 S:E\longrightarrow B.
\]
We next compute $E$ including its entries that change both positions.

\subsection{Counting on a separate mapping torus}\label{subsec:one-orbit}

There are two distinct uses of the index. First we need a choice of
end data with a single orbit. Then we need congruences on the traces,
even for a merge. We give the end calculation in the convention
$\langle c_1,[R]\rangle=2-2g$, using conjugation for the other
extremum.

\begin{lemma}\label{lem:one-orbit}
On any of the separate mapping tori the metrics can be chosen with
the prescribed long constant collars so that there is exactly one
critical orbit in the extremal sector. It is nondegenerate, and its
framing is the canonical surface framing.
\end{lemma}

\begin{proof}
Interpolate the hyperbolic metrics on $R$ between the constant
collars, using the given identifications. Slow the changes by a
factor $m$ on the intervening slots. Choose the horizontal lift of
the circle direction so that the metric derivative $h$ in horizontal
coordinates is divergence free. Indeed correct any lift by a vertical
vector field $V$ by solving the divergence equation for
$\mathcal L_V g_R$. The operator is elliptic and self-adjoint up to
the sign convention for divergence, with kernel the Killing fields,
hence invertible. The correction vanishes on constant product collars.
Linearizing scalar curvature now gives
$(\Delta_R+1)\operatorname{tr}h=0$ with the nonnegative Laplacian.
In dimension two the divergence equations for this trace-free tensor
give $\nabla_i h_{kj}=\nabla_j h_{ki}$.

Take the product with a second, time, circle. The orthogonal
horizontal and fiber planes give the positive spinor bundle
$\mathbb C\oplus K^{-1}$. Write $u=(1,0)$ and let the connection
induce $d$ on the first summand by projection. Its matrix and
determinant curvature are
\[
 \nabla_0=\begin{pmatrix}d&-Q^*\\Q&\nabla_C\end{pmatrix},
 \qquad |Q|\le C_0/m,\qquad F_C=i\omega_R .
\]
In fact the off-diagonal part comes from the second fundamental form
$-h/2$ in unit horizontal coordinates. The determinant connection is
the sum of the two projected oriented plane connections, since the
off-diagonal part has zero trace. The horizontal plane has flat
projected connection. On the vertical plane the derivative in the
circle direction is $\partial_s+g_R^{-1}h/2$ in horizontal coordinates.
Differentiating the fiber connection and subtracting the covariant
derivative of $g_R^{-1}h/2$ leaves the mixed curvature components
$\pm(\nabla_i h_{kj}-\nabla_j h_{ki})/2=0$.
The fiber curvature gives the displayed formula.

The self-dual sum of the area forms is closed by the trace condition
and acts by $-2i$ on $u$. Differentiating this eigenvalue equation
and contracting by Clifford multiplication gives $D_0u=0$, since
$\nabla_0u$ lies in the other eigenspace. The curvature equation holds
by the formula for $F_C$. The Dirac square gives
$\nabla_C^*Q=0$ and $|Q|^2+s/4+1/2=0$, with $s$ the scalar curvature,
in the normalization of \cite[(4.9), (4.14)]{KM}.

Write a general configuration as a twist by a line with connection
$a$ and spinor $(\alpha,\beta)$. The line has fiber degree zero.
For a critical point lifted to the time product put
\[
 \mathcal E=\int\left(
 |F_a|^2+|\nabla_a\alpha|^2+|\nabla_{C\otimes a}\beta|^2
 +\tfrac14(|\alpha|^2+|\beta|^2-1)^2\right).
\]
The spinor is bounded uniformly by the maximum principle. On each
fiber, expanding the two complex derivative squares and integrating by
parts bounds $\left|\int_R iF_{C\otimes a}|\beta|^2\right|$ by
$\int_R|\nabla^R_{C\otimes a}\beta|^2$. Thus
$\|\beta\|_2^2\le C_1\mathcal E$, by absorbing the cross term bounded
by $\|F_a\|_2\|\beta\|_\infty\|\beta\|_2$.
In the analytic energy of \cite[Definition~4.5.4]{KM}, the curvature
cross term integrates to zero by the degree condition. The diagonal
$|Q|^2$ term combines with the scalar curvature term to complete the
potential square. Integrating by parts using $\nabla_C^*Q=0$ bounds
the remaining derivative terms by
$4\int |Q|\,|\beta|\,|\nabla_a\alpha|$.
Consequently the difference of analytic energies from the solution
$u$ is $\mathcal E+O(\mathcal E/m)$, with constants independent of
the lengths of the constant collars. Both topological energies vanish
since the determinants are pulled back from the three-manifold.
By \cite[Proposition~4.5.2]{KM} both analytic energies vanish too.
Taking $m$ large gives $\mathcal E=0$, so $\beta=0$ and $\alpha$
is a parallel unit section.

For the linearization make the variation of the first component real
by infinitesimal gauge. For the variation $(b,v,w)$ of the twisting
connection and the two components the quadratic term of $\mathcal E$
is
\[
 \int\bigl(|db|^2+|dv|^2+|b|^2+|\nabla_C w|^2+v^2\bigr).
\]
The fiber inequality controls $\|w\|_2^2$ by this expression. The same
cross-term bound for the quadratic part, now with $|dv|+|b|$ in
place of $|\nabla_a\alpha|$, loses at most a fraction $O(1/m)$ of
it. Since the topological energy is constant, the energy identity
excludes a kernel modulo gauge. A Hessian kernel would lift to such a
kernel on the time product. At fixed lengths, compactness and the
implicit function theorem preserve the unique orbit and its framing
for sufficiently small exact perturbations, choosing the tame
gradient bound uniformly over the structures at these lengths
\cite[Corollary~10.7.4 and Lemma~10.7.5]{KM}.
\end{proof}

\paragraph{The marks through the saddle.}
Leave marked sections on both components, adding empty slots as
necessary. Every marked collar runs from an input to the output by a
product. The reconnection disk is disjoint from the marked collars.
In particular we do not stretch at the slits. Use
Lemma~\ref{lem:collar} with the same slow changes at all ends and with
the same length $2T$ at every mark. In the interior of a family the
hyperbolic paths on the marked strips extend from the faces by
interpolation and uniformization, retaining the constant end buffers.
The central saddle is a fixed compact piece. At a disconnected
section the reference energy and index bounds add over components.
For regularity take the external collar perturbations on the connected
trace. A cokernel element vanishing there vanishes by continuation
through the central region and then on both branches. On a disconnected
trace take independent tests on the components. Thus the sublinear
bound of Lemma~\ref{lem:collar} applies to the matched strips, also
over all the finitely many comparison families. The end calculation
above only changes the fixed metrics between the long collars. The
correction to the horizontal lift vanishes in the constant buffers.

Cut all marked products. At a reconnection the product rectangles
adjacent to the slits, together with the reconnection disk, give a
disk. On the transverse side the affected piece is therefore the
preclosure trace with a product collar enlarged by $R$ times this disk.
It retracts onto the original preclosure. For a merge of two local
mapping tori the affected piece is just $R$ times a disk, provided
that there is a mark on each circle. Local bypasses and twist letters
still go over their own duals once. Consequently the cut pieces on
the local side have second homology generated by the fiber. On the
transverse side the same holds when the sutured core has $H_2=0$,
as in Lemma~\ref{lem:transport}. On the new disk the canonical
framing extends by the surface-plane model, since the rotation of the
normal plane is independent of the point of $R$. Hence the saddle
preserves the core label. Indeed, changing the output by a core cycle
changes the extension obstruction by its injective image in the first
homology of the cut trace. For the local handles the loops disjoint
from the attaching curves test the full annihilator of these curves,
by cutting $R$ along them and using their independent duals. The
canonical models thus extend as in the connector calculation of
Lemma~\ref{lem:transport}. This argument also works with several
handles on disjoint patches. The index difference formula of
Lemma~\ref{lem:degree} now applies on each side where we have checked
the second homology. The possible changes are sums of fibers with
zero intersections and determinant evaluation divisible by $L=2g-2$.

\paragraph{The disjoint count.}
For this step we need the index congruence only on the local component.
Each of its ordinary fixed-parameter maps counts one on the unique
generators. For a twist this follows from the surgery triangle and
adjunction on the third resolution compressing a nonseparating curve
of the fiber \cite[proof of Proposition~2.11]{LY}. For a word use
composition, retaining the extremal summand by the product section.
For a local merge use excision. Each such trace therefore has an
index-zero reference with the required framings, obtained by counting
with generic fixed data of the same marked type. Every contributing
local solution of index at least minus the parameter dimension has
index zero modulo $L$ by the preceding cut calculation.

Choose the transverse families first. For the three identity cylinders
on the tree use the pullback forgetting the idle time. On a mixed
interval this leaves a free relative time and hence no isolated
transverse solutions. With no other event the constant cylinders count
one. Forgetting a time adds adjacent gaps, discarding an empty block at
a break, so these choices restrict to the prescribed faces. For the
remaining arrow keep the actual cylinder of $g$. On the separate local
factor use the same parameter space. Take regular families both for
that factor alone and over the transverse solution spaces, in particular
at the isolated transverse parameters. This is relative transversality
with independent collar perturbations on the two components. At a
broken face one uses the already chosen shorter families and their
common gluing lengths.

In a rigid pair over $d$ parameters the Fredholm indices
(before adding parameters) satisfy
\[
 i_A+d\ge0,\qquad i_D+d\ge0,\qquad i_A+i_D+d=0.
\]
Thus $-d\le i_D\le0$. Since $L>d$, we get $i_D=0$. Conversely each
isolated transverse solution acquires coefficient one from the local
count at its parameter. The vertex differential is the tensor
differential. Hence $E$ is four copies of $A$ with identity arrows
on the tree and the full cylinder matrix $F_g$ on the fourth edge,
including all transverse entries. This conclusion holds with arbitrary
second homology on the transverse side.

\subsection{The projection onto the positive position}\label{subsec:cylinder-projection}

Let $\Gamma=\operatorname{Mod}(W,\partial W)$. An element acts on
$A$ by a product identification in the auxiliary piece. Its map on
each vertex homology is the identity. Indeed use this diffeomorphism as
the preclosure identification in \cite[Definition~7.1 and
Theorem~7.2]{BS}. The gluing discrepancy is empty and using the
identity identification gives the same binary map. Use the fixed-genus
comparison of the preceding sections here.

Contract the transverse vertices to homology, making identical choices
on copies. Denote the resulting complex again by $A$. For $x\in\Gamma$
let $F_x$ be the resulting cylinder matrix. We use the convention that
products are compositions, with the right factor performed first.
Choose one representative of each class used below and the idle
cylinder for the identity. If the residual diffeomorphism differs
from its representative, transport its cylinder by an isotopy in
$W$ relative to the boundary. Use the same isotopy on both slit
copies and through the merge. It is supported off the other patch
and leaves the positive terminal copy fixed. This also covers a
nontrivial diffeomorphism in the identity class.
There are triangular homotopies
$F_{x,y}$ with
\begin{equation}\label{eq:cyl-homotopy}
 \delta F_{x,y}=F_{xy}+F_xF_y.
\end{equation}
Use two ordered cylinder times with nonnegative gap and the transverse
times. At zero gap use the composite, with a fixed isotopy to the
chosen representative. An infinite gap gives the product of matrices,
summing over the intermediate transverse position. The other breaks
give the differential terms. A change of cylinder data uses the same
construction with a path relative to the end systems. The isotopy
acts by a product on each marked strip and the slow paths extend as for
a continuation. In transferring a product include the contracting
homotopy at the intermediate complex. More generally, for a projection
$p$, inclusion $\iota$ and homotopy $h$ the terms for an interval with
successive nonempty blocks $U_1,\ldots,U_k$ are
\[
 pU_kh\cdots hU_1\iota .
\]
The identity in $\delta h=1+\iota p$ cancels the internal splits and
the other term gives products of the transferred matrices. An idle
time stays strict since $ph=h\iota=h^2=0$.

It is essential to choose a homotopy for $F_g+1$ that continues to
work if we retain an extra operation. We give the choice explicitly.
Let $J\subset\mathbb{F}_2[\Gamma]$ be the augmentation ideal. The group is
perfect by \cite[Corollary~4.16 and Theorem~5.2]{FM}. In fact the
nonseparating twists generate and are conjugate, and a lantern with
connected complement gives $4u=3u$ for their common abelianization
class. Thus $J=J^2$, since $x\mapsto 1+x\bmod J^2$ is an additive
homomorphism whose image spans $J/J^2$. For any chosen $n$ write
\[
 a=1+g=\sum_\nu x_{\nu,1}\cdots x_{\nu,n},\qquad x_{\nu,k}\in J .
\]
Use the same expressions, representatives and isotopies in matching
patches. Take $n$ greater by at least four than a bound on the length
of a strictly increasing transverse path, including any additional
operations. There are finitely many choices to make. No interval
needs $n$ cylinder times together.

Extend \eqref{eq:cyl-homotopy} linearly in both arguments. Each $F_x$
for $x\in J$ strictly increases the transverse position, since its
diagonal vanishes. For a word $x_1\cdots x_n$ add the homotopies
\[
 \sum_{k=2}^n F_{x_1\cdots x_{k-1},x_k}F_{x_{k+1}}\cdots F_{x_n}.
\]
The boundary telescopes to $F_{x_1\cdots x_n}+F_{x_1}\cdots F_{x_n}$,
whose last term is zero by length. Summing over $\nu$ gives a specified
$H_g$ with $\delta H_g=1+F_g$. This construction works over an entire
additional direction, with prescribed restrictions on its two faces.

In $E$ put $H_g$ in the entry from $0$ to $-$ and zeros elsewhere,
obtaining a matrix $H_g^{\mathrm{off}}$. Conjugation by the involution
$1+H_g^{\mathrm{off}}$ changes the fourth arrow to the identity. Now the
map $p_+$ that adds the two sink copies into the positive one and
kills the sources is a chain map, by $1+1=0$. On the capped system put
\begin{equation}\label{eq:cap-projection}
 \Pi=S_+\,p_+(1+H_g^{\mathrm{off}})S^{-1}.
\end{equation}
Here $S_+$ is the restriction of the merge to the positive position.
Use the contractions and their inverses to read this on the initial
complexes. The restriction of $\Pi$ to the positive position is
homotopic to the identity. The off-diagonal equation over a disjoint
extra arrow gives the asserted naturality homotopy. All the operations
preserve the transverse weights. A surface carried unchanged off the
patches has its product throughout these traces, so we may also split
by that surface degree.

\subsection{Why the filling map is an equivalence}\label{subsec:rotated}

Define $Q_c$ by meridian surgery over the entire graph followed by
\eqref{eq:cap-projection}. Absorb the recovered product bands into the
auxiliary surface and undo the turns over the disk. This gives the
target in Proposition~\ref{prop:cap}. In particular on the positive
position $Q_c$ is homotopic to ordinary meridian surgery with these
identifications. It remains to check that the map is an equivalence
on each transverse diagonal. The chosen nullhomotopy in the map from
a cone can affect its rank, so exactness of a triangle of groups at
this vertex would not suffice.

\paragraph{Exposing the annulus.}
Use the convex decomposition in the proof of
\cite[Proposition~4.1]{LYSurg}. We use its local contact geometry
only. Pushing the twisting annulus into a product collar cuts off a
standard solid torus $V_1$ of twisting $-1$, leaving a shortened
copy of the original object. The two dividing curves on $V_1$ meet
a meridian disk once each. Thus $V_1$ is an annulus product.
The two bypasses and the ordinary twist parallel are on its outer
face. On the interface there are two spanning dividing arcs. Glue
first on a rectangular disk about one of them by a product one-handle.
Call the resulting object $L_1$. Thickening the complementary rectangle
gives a contact two-handle on the back. Its attaching annulus consists
of the two remaining rectangles and the joining strips on the band.
Denote its map by $G_1:L_1\to A_1$ in the surgery convention, where we
use object names also for their complexes and $A_1$ is the original
ambient object. Use $L_2,A_2,G_2$ after the additional turn.

On the input $G_1$ is an isomorphism on homology. Forming $L_1$
from the shortened object adds one product band, since one can absorb
the ball at the joining disk and present the product annulus as a disk
with a band. Following this band by $G_1$ restores the invariant
collar \cite[Proposition~4.6]{Li}. No analogous assertion for $G_2$
is required. At the level of closures keep the joining band from the
start and use the boundary-framed pushoff for $G$. Its support and
the product band recovered from it are off the front annulus. The
straightening of the through arcs, the two bypass bands, their
identifications and the twist parallel on the front are therefore
unchanged. The local surface $W$ after the front cap is the same on
the two layers. The rest of the auxiliary surfaces can be matched
relative to this patch, since their complements are connected with
the same genus and boundary markings. Any remaining exterior gluing
change is the same at every local position. We can thus retain $G$
as one extra coordinate when constructing $\Pi$.

Write $U_j$ for compression at the front parallel on $L_j$ and $B_L$
for the common compressed object. The map $U_1$ is an isomorphism on
homology. To see this directly in the product annulus, choose the
joining disk on the back and cut the annulus into a disk containing
that foot and one band away from it. The front parallel goes once
around the annulus. In the boundary of the product it goes once in
the longitudinal direction and crosses both dividing longitudes
once. Move the two crossings into the passage over the band, with
the complementary segment on one side of the divide. In product
coordinates this amounts to concentrating the meridional turn of
the parallel on the band interval. The complementary arc can be
taken off the joining disk. This is exactly the one--two cancellation
of \cite[Lemma~3.12]{Li}.

Denote the positive and identified negative bypass maps on the
exposed torus by $P,N:L_1\to L_2$. On homology the capped-strip
calculation of Section~\ref{subsec:slits} gives
\[
 (U_2)_*P_*=(U_1)_*=(U_2)_*N_* .
\]
Hence both bypass maps are injective and $(U_2)_*$ is onto.
The meridian disk of $V_1$ off the foot is a product disk, so its
grading has width zero. It has four marks after the twist.
Use one common exterior stabilization of the output disk and both
detours. By Lemma~\ref{lem:shift}, the two incoming choices differ
by two in doubled evaluation and agree on the output. Thus the images
are in different degrees on the whole exposed group, and $P_*+N_*$
is injective. The ordinary triangle in the order
$L_1\to L_2\xrightarrow{U_2}B_L\to L_1$ now gives
\begin{equation}\label{eq:exposed}
 \operatorname{im}(P_*+N_*)=\ker (U_2)_* .
\end{equation}
Indeed the image is contained in the kernel and both have dimension
$\dim H_*(L_1)$. We have used the degree calculation only for a
product disk on the exposed object.

\paragraph{A cone map over the back handle.}
At both layers, write $I$ for the initial complex, $J$ for the
positive output and $B_0$ for the compressed output. All three are
now systems over the extra coordinate $G$. Contract $b\to -$ in
the four-position system. Explicitly, write $P:I\to J$, $C:b\to J$,
$A:I\to -$, $U':b\to -$ for its edges. For a triangular inverse $V$
of $U'$ and $\delta T=1+VU'$ the map
\[
 (x,z,y,w)\longmapsto (x,y+CVw+CTz)
\]
takes the total complex to the cone of $f=P+CVA:I\to J$.
Substitution gives the chain equation, and the kernel is the
contractible cone of $U'$. A section fixing $J$ is obtained by
correcting a linear section fixed there by the contracting homotopy
of the kernel applied to its chain defect.

After this section the geometric map has the form
$Q(x,y)=r x+U y$ with $U:J\to B_0$ the ordinary compression.
In fact its restriction to $J$ is homotopic to that compression over
the entire extra coordinate by \eqref{eq:cap-projection}. Add the
boundary of this homotopy extended by zero on $I$, changing $r$ as
well. The chain equation now reads $\delta r=Uf$. Hence
\[
 q:I\longrightarrow\operatorname{Cone}(U),\qquad x\longmapsto(fx,rx)
\]
is a chain map over $G$. Its cone and the cone of $Q$ have the same
three-term total differential with entries $f,U,r$, up to order and
shift. On the exposed layer the projection
$H_*(\operatorname{Cone}(U))\to H_*(J)$ identifies its domain with
$\ker U_*$ by surjectivity. By \eqref{eq:exposed} the map $q$ on
that layer is an equivalence for \emph{every} such $r$.

Rotate the surgery triangle so that $J\to B_0$ is the first arrow.
Its third term is $I$. The back handle induces an equivalence on
$\operatorname{Cone}(U)$ because it induces $G_1$ on this third term.
More explicitly, take the three surgery digits for the rotated triple
and two digits for the disjoint back handle in
\cite[Proposition~5.6, Lemma~6.1 and Theorem~6.2]{Bloom}.
The entries
from digits $0,1$ to $\infty$ give a map from the cone to the third
term over the back handle. Its diagonal blocks are the surgery
equivalences. Its off-diagonal equation intertwines the back maps up
to homotopy. The dual knot and exceptional neighborhood are off the
back handle, and the product section restricts the calculation to
the prescribed summands. If the original square used different
families, compare the whole square by a continuation coordinate,
which gives an equivalence on both cones. Since $q$ also intertwines
the back maps and is an equivalence on the exposed side, it is an
equivalence on the ambient side. The same follows for $Q$. Filtering
by the remaining positions proves the asserted equivalence, including
after setting any subset of the remaining variables to zero.

\subsection{Degrees in a partial filling}\label{subsec:graded-fill}

\begin{lemma}\label{lem:graded-cap}
Suppose $P\subseteq D$ and the drill $X_P$ has $H_2(X_P)=0$ with
free first homology. Suppose the same is true at the two ends of any
additional compression on the $P$ drills. Keep the exponent lift in
the $P$ variables. On the reduced complexes the comparisons removing
$D\setminus P$, changing the exterior data, or applying the compression
or its turn have degree zero modulo $L$, after matching the additive
constants on the lifts. A term of exponent $u$ changes the constant
affine label relation by $q_P(u)$ in the common quotient, projecting
the output in the turned case. We use the state-cycle convention here,
subject to the common choice of direction settled in
Section~\ref{sec:comparison}.
\end{lemma}

\begin{proof}
First check the core of each cut trace. If $P\subseteq R'\subseteq D$,
the pair sequence for the disk-times-interval fillings gives
\[
 H_2(X_{R'})=0,\qquad
 0\longrightarrow\mathbb Z^{R'\setminus P}
 \longrightarrow H_1(X_{R'})\longrightarrow H_1(X_P)\longrightarrow0 .
\]
A compression between the two drilled ends gives the same calculation
with the single class of its attaching curve in the kernel. In a
preclosure trace the active bypasses have an identity intersection
matrix up to signs with the duals of their own auxiliary bands,
whereas the filling or compression curves pair by zero. Removing
the bypass generators thus leaves precisely the quotient of core
homology just described. There is no new second homology. On the
turn, first use the turned trace, whose first homology is the same
quotient of the uncompressed group, and then attach the bypasses,
whose duals still work there.

As in Lemma~\ref{lem:transport}, test the extension obstruction by
the squares over loops of the common auxiliary surface with the
active bands removed. Their evaluations vanish by the product
restriction, leaving the obstruction in the core quotient. Changing
the end structures changes it by their opposite pushforwards. This
gives an affine quotient, or its converse for the turn, and proves
commutation on squares for all formal labels. Exterior gluing changes
use the identity on the core and are bijections there. In fact,
relative to the reserved patches, the remaining gluing difference
is supported on the connected exterior. Add spare genus there and
write this change as nonseparating twists by
\cite[Corollary~4.16]{FM}, using inverses of equivalences if needed.
These changes can be made at all positions with the same exterior
word. The negative arrows in the remaining directions project to the
same translations by the meridians. This proves the monomial rule
of the lemma, including through intervening acyclic positions.

For the degrees, a cylinder supported in $W$ fixes the formal labels
of $A$. The canonical structure on the auxiliary product is carried
to itself by the surface derivative and a homotopy of metrics
relative to the boundary. Its reference index at any fixed label is
a homomorphism $\Gamma\to\mathbb Z/L$ by composition and isotopy,
hence zero by perfectness. With $r$ transverse events a cylinder
entry has index $-r$ and a multiplication homotopy has index
$-r-1$. Thus $F_g$ has degree zero and $H_g$ degree $-1$ on $A$.
Put the unique local generator in degree zero at a source and one at
a sink. Its reference indices on the local arrows are zero by the
disjoint count. In particular the degree increments around the
capped circle sum to zero. Transport these potentials through the
merge by the negative of its reference index, using the cut calculation
in Section~\ref{subsec:one-orbit}. The ordinary increments on the
merged side follow by square additivity. The merge matrix has degree
zero since its entries over $r$ other events have index $-r$.
With the sink shift, $1+H_g^{\mathrm{off}}$ has degree zero as well.
Matching constants on the terminal copy gives degree zero for $\Pi$.

For an extra surgery choose the potential on the quotient side first
and determine it on every preimage by requiring increment minus the
reference index in the actual direction. Each preimage has just one
image in the quotient. The ordinary increments on the other side
follow from squares, including for the turn. Starting with the
compression, pull these choices back through the successive capped
systems and the deeper surgeries. Each intervening homogeneous
contracting homotopy contributes index $-1$, so the conclusion
survives every transfer and triangular inversion as in
Lemma~\ref{lem:degree}. Pulling the result to the full $D$ lift gives
the original increments there. The difference is constant on each
connected component, so the original splittings within a vertex
label or a positive label are still homogeneous. We have used no
grading on the filled manifold.
\end{proof}

\subsection{Changing the order of connector slots}\label{subsec:swap-slots}

The same graph at an object will be used for different subsets $P$.
For the separation in Section~\ref{subsec:slits} we must bring any
chosen list to the front. We justify the continuation used here,
including the estimate needed for the other marked sections during
this change.

Interchange adjacent slots from distinct patches, preserving the
order within each list. Forget just the intervening mark. First
shorten its long collar, then interchange levels in the resulting
bounded slot, then restore the long collar. On either footprint
move its level by an increasing change of coordinate tapered to
zero at the boundary. The two changes commute. They extend across
the surgeries since their surface twists have disjoint supports.
The end transport on the combined slot is unchanged, including
at positions where a letter is absent. These are continuations on
the same identified operations and preserve all marked exponents.

The combined slot has at most two curves, with independent duals
in disjoint patches. Cutting along them shows that loops off both
span their intersection annihilator. Hence the canonical models
extend over the slot and $H_2$ of its trace is still generated by
the fiber. At an end with the finer marks, joining the two canonical
product models gives the coarser canonical model. Their relative
indices on each fine summand agree by the same cut uniqueness.
Consequently the old splittings can be used, and the calculation of
Lemma~\ref{lem:graded-cap} applies to the continuation provided the
other framings extend.

\paragraph{Shortening a collar.}
A naive interpolation on a region of volume of order $T$ would not
give the sublinear bound for the remaining marks. We use a disk
times $R$ in the empty interval about the forgotten mark. In the
disk take a rectangle with incoming coordinate $-T\le s\le T$ and
bounded normalized time. On the upper edge identify $[2,T-2]$ with
$[-T+2,-2]$ by $s\mapsto-s$. The identification gives an annulus.
Fill its inner boundary, made from the middle segment, by a disk.
Join the two short outer segments to a bounded outgoing product strip.
Smooth each junction in a fixed-size region in a final product buffer.
The result is a disk with the required incoming and outgoing intervals.
Take the identity in the $R$ coordinate across the seam. Reverse this
model for lengthening.

Use identical metric paths on the two arms. Before the seam the
metric is
\[
 ds^2+A_0^{2\lambda(\tau)}d\tau^2+g_R(\tau),\qquad A_0=\sqrt T ,
\]
with $\lambda=1$ where the hyperbolic metric varies and $\lambda=0$
and constant metric in the final buffer. At the outer ends taper the
time scale as in Lemma~\ref{lem:collar}. The seam itself is product
and the cap and outer junctions have bounded geometry and volume. In a
broken family the disk belongs to the block of the comparison event,
and earlier and later blocks use the long and short vertices,
respectively. With gaps bounded, identify the time intervals before
the seam by increasing reparametrizations fixed up to translation
near the ends. Extend the prescribed paths over the parameter cells
by interpolation and uniformization, keeping the two arms identical
and the constant buffers fixed. On the cap and short joins use
interpolation relative to their product collars in the fixed charts.
This gives bounded derivatives in the normalized coordinates,
independently of $T$. The intermediate short slot has a fixed length
sufficient for the slow changes at its vertices.

For the energy estimate the rectangle is integrated over complete
fibers. Its loss is $O(T/A_0)$ on the varying part and zero on the
constant part. The outer buffers cost $O(A_0(1+\log^4 A_0))$ and the
cap and joins cost $O(1)$. For the reference topological energy the
twisting line on the disk times $R$ is trivial by its fiber degree.
The vacuum trivialization on the deep incoming interval extends,
since that interval times $R$ includes by a homotopy equivalence.
After truncating the ends to vacuum we can therefore use the
pullback connection on the long rectangle with curvature square
zero. Use bounded transitions at fixed distances from its outer
ends. The change back to the actual critical points costs
$O(1+\sqrt T)$ by transgression as in Lemma~\ref{lem:collar}.
The reference index bound uses the corrected invertible operators
at the long and short ends separately. Varying the disk model
continuously relative to the stretched boundary charts preserves
the Fredholm index with those end corrections. Thus the same
sublinear budget holds on the retained products. This proves the
framing assertion for every interchange. At all parameters one,
the change is the usual continuation of the parametrized graph.
The choices of heights inside separate footprints with the internal
orders fixed form a contractible set, so two such changes with the
same ends agree up to continuation homotopy.

\subsection{Two capped positions}\label{subsec:two-caps}

It remains to compare the two orders of $Q_i,Q_j$. In this argument
all parameters are one. The two deeper surgeries commute by
\eqref{eq:extra-events}, and either projection can be made over the
other deeper surgery. We are thus reduced to two already capped
directions with all remaining positions retained. We first put their
projections on the same exterior complex. We then check that the
specific homotopies chosen in Section~\ref{subsec:cylinder-projection}
give commuting maps there.

\paragraph{Nested cuts.}
To isolate $i$ first, use four free levels $t_0<t_1<t_2<t_3$.
Put the $i$ slab between $t_1,t_2$, the capped $j$ bypass between
$t_0,t_1$ and the $j$ letters between $t_2,t_3$. This leaves the
$j$ surgery on the core side of the first $i$ slit. The two parts
of the $j$ list become consecutive upon removing the $i$ slab.
The transport on each footprint, including its fixed gluing, lies
in its own part, with identity transport on the other footprint.
The exterior piece has identity transport on both. This is exactly
the coordinate choice of Section~\ref{subsec:slits} made on disjoint
supports. At every unoperated piece retain the induced product
identification on that footprint.

Write $D_{ij}$ for the joint mapping torus obtained by closing the
outer slab, $D_i,D_j$ for the individual mapping tori, $A$ for the
exterior, and $M_j$ for the merge of $A$ with $D_j$. The two cuts on
$D_j$ at which we insert the inner piece and reconnect to the exterior
are distinct. The corresponding reconnection disks are disjoint. We
therefore have a homotopy commutative square
\[
 \begin{CD}
 A\sqcup D_j\sqcup D_i @>{S_i}>> A\sqcup D_{ij}\\
 @V{T}VV                         @VV{T}V\\
 M_j\sqcup D_i @>{S_i}>> B .
 \end{CD}
\]
Here the entries denote systems and the maps include all the transverse
terms. Use both tree changes of coordinates on the upper row, only
the $i$ change on the bottom left, and the original coordinates on
$B$. These are conjugations of the square. The upper arrow keeps the
coordinates on $A$ unchanged. On the left the $j$ coordinate change
is undone off the $i$ patch.

On the upper row delete the separate local generators by the disjoint
count. Under this identification the upper arrow is the identity,
including its higher entries. Indeed use at least one mark on each
local circle away from the reconnection. The cut through the local
merge leaves $R$ times a disk with adjacent product rectangles. Any
two local bypass curves have independent duals. The fixed-parameter
map counts one by excision and composition with the twists. Thus the
same index calculation as in Section~\ref{subsec:one-orbit} forces
index zero on that entire local trace. The exterior data forget the
merge time, so there is no rigid mixed term. On the left, keep $D_i$
separate. The $i$ cylinders act on both $A$ and $D_j$ and extend over
$T$ by the common surface map on the reconnection disk. On $D_j$
their count is one by the same argument. This works for all the
composition homotopies in $H_g$, keeping the merge as a transverse
operation. Prescribe the data with both local components omitted
first, then the separate factors and their fiber products over the
common parameters, finally the merging families relative to these
faces. The projection on the left therefore intertwines $T$ with
its positive-face restriction up to homotopy.

Conjugate by the horizontal equivalences. It follows that the
$i$ projection on $B$ intertwines the right-hand merge with its
positive-face restriction and the cylinder projection on $A$ with
the $j$ cylinder direction retained. To obtain this conclusion
for $j$ with the \emph{same} right-hand merge, exchange the local
lists with only the outer pair of slits present. Move the two bypass
levels on disjoint footprints and interchange the letters by
Section~\ref{subsec:swap-slots}. Over each continuation the combined
slot on $D_{ij}$ still has independent duals, hence the separate
count is one. Use the idle continuation on $A$. Thus the identification
after deleting the joint generator is the identity on the full
system. The ambient identification is the actual height continuation.
On a positive face the inactive footprint carries just its fixed
transport, which can remain inside the outer pair and outside the
active inner slab. Hence the second projection is tested using
the restriction of the very same merge. This reduces the order
question to the cylinder calculation below.

\paragraph{Two cylinder directions.}
In each tree-normalized graph divide out the contractible subcomplex
spanned by $b$ and the sum of the two target copies. The projection
of Section~\ref{subsec:cylinder-projection} vanishes on it. The two
quotients commute because a tree edge is a strict identity with no
mixed entries. The survivor in each direction is an arrow from the
initial copy to the positive one, given by $F_a$ for $a=1+g$ in
the corresponding augmentation ideal. In the two directions write
$a$ and $b'$ for these elements. The total differential on the four
remaining copies of $A$ includes a mixed component. We give the
calculation of the homotopy between the two projections, retaining
this component.

For a patch with augmentation ideal $J$ use the free graded algebra
with symbols $[x]$ in degree zero and $[x|y]$ in degree $-1$, linear
in each entry in $J$. Its differential is the derivation
\[
 d[x]=0,\qquad d[x|y]=[xy]+[x][y].
\]
The map $F$ that takes these generators to $F_x,F_{x,y}$ is a
differential algebra map by \eqref{eq:cyl-homotopy}. Each word in
the expansion of $a$ gives a telescoping sum as above. In this
notation the sums for the two patches are elements $P_i,P_j$ with
\begin{equation}\label{eq:word-boundary}
 dP_i=[a]+W_i,\qquad dP_j=[b']+W_j ,
\end{equation}
where the $W$'s are sums of words of length $n$ in degree-zero
letters. For instance the term indexed by $k$ of $P_i$ is
$[x_1\cdots x_{k-1}|x_k][x_{k+1}]\cdots[x_n]$.
In particular $F(P_i)$ is precisely the chosen $H_g$.

For generators $U,V$ in the first and second patch let $T(U,V)$
be the count with both lists of cylinders, of degree $|U|+|V|-1$.
In particular $T([a],[b'])$ is the mixed differential component.
Each length-two list has its own nonnegative gap. There is no
inequality between the two lists. At equality merge the corresponding
pair, using the chosen isotopy in that patch. These data agree at
the double equality since the isotopies have disjoint supports.
At a breaking face take a nonempty initial segment and a nonempty
final segment of the combined events respecting the two orders,
allowing either list to lie entirely on one side. Within a block
use its ordered times modulo translation. In a chart at a break the
within-block equalities are independent linear conditions on the
times, and the infinite gaps have the usual exponential collar
coordinates. This supplies the compatible corner charts and the
relative extensions of Section~\ref{subsec:extra-events}. In
particular a break separating \emph{both} pairs is a single face.
The boundary formulas persist after vertex contraction by the
nonempty-block formula following \eqref{eq:cyl-homotopy}.

To keep track of that single face, extend $T$ to products as follows.
First, for a generator $U$ and a word $V_1\cdots V_k$ in the second
patch, sum over cuts of the list $U$ into $k$ consecutive, possibly
empty, parts. Multiply the $T(U_l,V_l)$ in order, reading
$T(\varnothing,V_l)=F(V_l)$. For products in the first patch use
\[
 T(U_1U_2,V)=F(U_1)T(U_2,V)+T(U_1,V)F(U_2).
\]
In particular a two-letter list $[x|y]$ in the first patch gives
\begin{align*}
 T([x|y],V_1V_2)
 &=T([x|y],V_1)F(V_2)+F(V_1)T([x|y],V_2)\\
 &\quad +T([x],V_1)T([y],V_2).
\end{align*}
The last term occurs only in this rule. With these conventions
\begin{equation}\label{eq:mixed-identity}
 \delta T(U,V)=T(dU,V)+T(U,dV)+F(U)F(V)+F(V)F(U).
\end{equation}
For generators the equality faces give the merged letters in $d$.
The two breaks separating the lists give the last two products.
The breaks splitting just one pair give its two terms with the other
list on one side. When both lists have length two there is one
further break, contributing $T([x],[z])T([y],[w])$ for
$U=[x|y]$ and $V=[z|w]$. Thus all seven proper splits occur once.
For products in the second patch the formula follows by the derivation
rule for $\delta$. In the two-letter case the boundary of the extra
product supplies the two commutators with $F([x])$ and $F([y])$
needed to distribute $T([x][y],V_1V_2)$. For products in the first
patch apply the displayed two-term rule, where the two intermediate
products cancel. This proves \eqref{eq:mixed-identity} by induction.

Multiplying the triangular matrices on the second cone gives
$T(P_i,[b'])$ as the off-diagonal block of $F(P_i)$.
In the opposite order the corresponding
component is $T([a],P_j)$. Indeed for a single first letter the
cut formula inserts that letter at just one position of the other
word. The two projections therefore agree on either terminal face,
and on the initial pair their sum is
\[
 T(P_i,[b'])+T([a],P_j)+F(P_i)F(P_j)+F(P_j)F(P_i).
\]
In \eqref{eq:mixed-identity} with $U=P_i$, $V=P_j$ the only other
terms are $T(W_i,P_j)$ and $T(P_i,W_j)$. Both vanish. In the first
at least $n-1$ single letters give strictly increasing transverse
maps. In the second at most two letters of $W_j$ meet a nonempty
part of the first list, so at least $n-2$ strictly increase the
transverse position. All remaining matrices are triangular. The
length bound excludes both products. Consequently $T(P_i,P_j)$
on the initial pair, extended by zero elsewhere, gives the desired
homotopy. This argument proves compatibility of the chosen
homotopies, without any uniqueness assertion for a nullhomotopy.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:cap}]
The equivalence and its positive-face restriction were proved in
Section~\ref{subsec:rotated}. For a disjoint operation use
\eqref{eq:extra-events} over that operation, first for the deeper
surgery and then for the projection. All changes of exterior and
slot order retain the corresponding terminal identifications.
The two-position argument proves equality on homology after an
adjacent interchange. Such interchanges relate every two orders.
After removing all positions the remaining closure computes $M(X)$
by Section~\ref{sec:binary}. This proves the proposition.
\end{proof}
\section{One isomorphism at each end}\label{sec:comparison}

\begin{proposition}\label{prop:finite}
Take any finite directed graph of nonempty balanced sutured
manifolds with connected boundary. Allow parametrized identifications,
compressions and turned compressions, with any identifications of their
ends. There is one isomorphism $\phi_X:H(X)\to M(X)$ at each vertex
such that for every edge $e:X\to Y$,
\[
                    M(e)\phi_X=\phi_Y H(e).
\]
\end{proposition}

We first construct the comparisons needed to examine one edge.
At the drilled end the map is determined by ranks in a single disk
grading. A second use of the lifted degree then rules out corrections
when the strands are filled. It is essential to account for the
strands belonging to the \emph{other} edges at the same vertex.

\subsection{Choosing the data}

Subdivide a loop by giving its target a fresh copy and adding the
identification back. The latter equation will force the two choices
to coincide. Apply Lemmas~\ref{lem:band} and~\ref{lem:common}. Use
$J,D$ for the common diagram and its list at $X$, and reserve $P$
for the sublist of the edge under consideration. Use primes at the
other end, with the two copies of $P$ identified.

Match the local patches and return bands for the two occurrences of
each strand of $P$. Include the parallel arcs for all surface tests,
the connector slots, and the words for the two bypass identifications.
Keep the part of each return band carrying the local curves fixed.
The outer portions of the surfaces extend into a connected auxiliary
surface of sufficiently large genus. Each matched pair occurs at
most once in any one list $D$, so one ordering of the pairs and the
unmatched marks suffices for the choices in
Section~\ref{sec:marked}. Choose all twists first, then a common
genus with $L=2g-2$ larger than all parameter dimensions and at
least two larger than every relevant nice state count. Enlarge the
genus away from the reserved subsurfaces. Use the same data on every
repeated face, including the vertex and positive splittings on $J$.

For each $P\subseteq R\subseteq D$, filling $R\setminus P$ attaches
disk products to $X_R$. The end $X_P$ is a handlebody by the
\emph{adapted} presentation. The relative homology sequence gives
\begin{equation}\label{eq:sublist}
 H_2(X_R)=0,\qquad
 0\longrightarrow\mathbb Z^{R\setminus P}
 \longrightarrow H_1(X_R)\longrightarrow H_1(X_P)\longrightarrow0 .
\end{equation}
Indeed the relative groups are freely generated in dimension two
by the meridian disks and zero in the other dimensions. In particular
$H_1(X_R)$ is free. Across the compression $E_P\to B_P$ the same
calculation, with the compression disk in place of the meridian
disks, gives
\begin{equation}\label{eq:primitive}
 0\longrightarrow\mathbb Z\langle h\rangle\longrightarrow
 H_1(E_P)\xrightarrow{\rho} H_1(B_P)\longrightarrow0 .
\end{equation}
Here $h$ is the attaching class. It is primitive on $E_P$ even
when its image in $E$ vanishes. These are the independence statements
we will use. There is no independence assumption for $q_D$ itself.

\subsection{The comparison over the remaining marks}

Put $C=D\setminus P$ and $C'=D'\setminus P$. For an edge use
the following diagram of polynomial complexes.
\begin{equation}\label{eq:incidence}
 K_D(t_P,1_C)\xrightarrow{A}K_P(t_P)
 \xrightarrow{F}K'_P(t_P)
 \xleftarrow{A'}K'_{D'}(t_P,1_{C'}).
\end{equation}
Each outer arrow caps the complementary list and changes the
exterior of the inherited closure to the chosen adapted one. We
allow a zigzag in such an arrow. At one, $H_*(A(1))$ and
$H_*(A'(1))$ denote the isomorphisms in the displayed directions,
composing the induced maps of the forward arrows and the inverses
of those of the backward arrows. The middle operation is the
identification or the actual extra surgery with its product band,
in the appropriate direction.

To see that the exterior change can be made over the whole system,
undo the twists over the caps and absorb the recovered bands off the
$P$ patches. The remaining auxiliary surfaces have the same genus
and the same prescribed boundary intervals. They are connected, so
surface classification identifies them relative to these intervals.
The discrepancy in the gluing is supported on the connected exterior
of the reserved patches. Express it in nonseparating twists there
\cite[Chapter 4]{FM}, using spare genus in this exterior. Use
the same change and its own connector slots at every position.
Inverse letters are implemented by backwards equivalences. Take
their polynomial inverses only after reduction.

At all ones Proposition~\ref{prop:cap} allows us to compute $Q_D$
with $C$ first, and $Q_{D'}$ with $C'$ first. The remaining caps
commute across the extra operation on homology. Consequently
\begin{equation}\label{eq:atone}
 Q_{D'} H_*(A'(1))^{-1}H_*(F(1))H_*(A(1))=M(e)Q_D.
\end{equation}
At $t_P=0$ the outer arrows are equivalences. The middle operation
on positive homology is the geometric operation on the two drills.
Indeed retain this operation as an extra direction in the positive
surgery lattice of Lemma~\ref{lem:ordinary-cube}. In each cone
comparison the off-diagonal block $b$ of the comparison satisfies
$\partial b+b\partial=f_1 a_0+a_1 f_0$, where $a_0,a_1$ resolve
the two ends and $f_0,f_1$ are the extra operation before and after
resolution. Resolving the positive directions one at a time thus
undoes the returns while carrying that operation along. The same
calculation applies to continuation of the diagram and preserves
any common product test disjoint from the surgery.

\begin{lemma}\label{lem:edge-degree}
After the contractions in \eqref{eq:incidence}, a term of exponent
$u$ shifts the affine label relation of the constant term by
$q_P(u)$ on the compressed side, in the state-cycle convention fixed
below. For a turn project the output to that side. For an
identification use the transported labels. On the lift recording
the $P$ exponents the reduced map has degree zero modulo $L$.
\end{lemma}
\begin{proof}
The handlebody calculation \eqref{eq:sublist} and the primitive
kernel in \eqref{eq:primitive} verify the hypotheses of
Lemma~\ref{lem:graded-cap} for both outer arrows and the middle
operation. For an identification transport the entire system.
It remains to identify the translations in the two adapted diagrams
using the same surface tests.

In the formal affine relations the increments of negative arrows
commute with the quotient on each square. Their calibration by the
positive tests of Lemma~\ref{lem:domains} therefore gives the stated
translation, up to the common direction of the state labels.
Indeed represent a test on $B_P$ by a circle-valued map. Make it
constant on the compression ball and a collar by homotopy extension.
A regular level away from that value misses the attaching annulus
and pulls back to $E_P$, with identical evaluations on the marked
meridians. The slits of Lemma~\ref{lem:band} allow the additional
boundary marks on either side. These tests span the rational dual
on the quotient. A square with support on only one side inherits
the formal translation from that side. If no source in a direction
survives vertex contraction, a negative step cannot start there.
This is why an acyclic intermediate position creates no new freedom.

Match the potentials first across $F$ and then back along $A,A'$
as in Lemma~\ref{lem:graded-cap}. On each component of the full
lift this changes the potential by a constant, so we can use the
same homogeneous splittings for every incident edge. The degree
assertion concerns only the $P$ lift.
\end{proof}

For precision about reduction, apply the inclusion and projection of
Lemma~\ref{lem:eliminate} at the two common ends. At $t_P=0$
split the resulting constant differential into its homology and
contractible pairs within each drilled label, homogeneously for the
cyclic and integer degrees together. This is possible since the
state basis is homogeneous for both and the differential has fixed
degree in each. Split separately on components of its nonzero
entries, so translating the lift, which changes degrees by constants
there, preserves the splitting. Use this very splitting on both
sides of the differential comparison, dualizing for a simultaneous
transpose. Perturb by the positive powers of $t_P$. On the adapted
systems take positive homology at zero. The reduced outer maps and
their inverses are polynomial by the strictly increasing filtration
of Lemma~\ref{lem:domains}.

The constant bases coincide under the outer maps. Indeed, projecting
state-cycle differences from $D$ to $P$ forgets just the complementary
meridians. This gives the same differences as punctured naturality
by Lemma~\ref{lem:labels}. Each adapted label occurs once since a
domain of vector zero on a full diagram is zero. A translation of
a free abelian group preserving a nonempty finite set is zero.
This fixes the offset, and the nonzero coefficients are one.

\subsection{The constant term and the direction of the differential}

\begin{lemma}\label{lem:constant}
In the adapted state bases the constant map is $x\mapsto xc$ for a
compression. For a turn it sends $xc\mapsto x$ and kills all other
states. For a diffeomorphism it transports states.
\end{lemma}
\begin{proof}
The preceding label argument proves the assertion for a
diffeomorphism. For a compression use the surgery triangle of the
boundary-framed pushoff on the drills. On the Heegaard side this
description follows from \cite[Theorem 4.14 and Lemma 4.20]{LYenh}.
On the monopole side it is the definition in Section~\ref{sec:binary}
and the ordinary triangle on the closure, restricted by the product
section. The surgery output differs from $B_P$ by a product band.
The third resolution is $E_P$ with a boundary twist, since changing
the surface slope by one twist changes the boundary parametrization
by a Dehn twist. Thus the three underlying manifolds have zero
second homology. Use the dual triangle for the turn.

Let $s$ be the number of old states. For $s=0$ the assertion is
forced. Otherwise test by the crossing disk at $c$ in $B_P$.
The difference between $xc$ and the state using a finger crossing
traverses the crossing tube once. Hence the disk gives a primitive
test and its two degrees record precisely whether $c$ is occupied.
Use the common regular level constructed in
Lemma~\ref{lem:edge-degree}. It stays disjoint from the twist and
extends by a product through the three traces. Each arrow preserves
its relative grading up to translation, by restriction of the
triangle structures on the Heegaard side and by the common closed
surface on the monopole side. The extra product disk has constant
degree.

Write $s+r$ for the number of compressed states, so $r\geq 2s$.
On the Heegaard side the drilled differential is zero. The inclusion
is injective and its cokernel is the $r$-dimensional unoccupied
slice. In the turned triangle the projection is onto with that slice
as kernel. Exactness therefore puts the third group in a single
degree, of dimension $r$. By Corollary~\ref{cor:surface} the same
holds on the monopole side. Exactness determines every rank from
the three dimensions. The monopole cokernel, or kernel for the turn,
is consequently supported in one degree of dimension at least $r$.
The occupied slice has dimension $s<r$. Thus in the forward case
the image is precisely the occupied slice, and in the reverse case
the kernel is precisely the unoccupied slice.

The old state paths for $x,y$ also compute those for $xc,yc$ under
$\rho$. The label relation of Lemma~\ref{lem:edge-degree} therefore
matches the occupied lines individually by the finite translation
argument. All units are one.
\end{proof}

\begin{lemma}\label{lem:orientation}
In gluing orientation the differential of
Proposition~\ref{prop:differential} has the Heegaard direction.
\end{lemma}
\begin{proof}
The possible reversal is common to all diagrams, since it comes from
the order of the two colors at a crossing. Use the product sutured
annulus, with parallel spanning arcs closed across the band so as
to cross once at $c$. This compresses to a once-sutured ball.
Insert the finger of Lemma~\ref{lem:band}, and stabilize twice
in the exterior on both diagrams. There is one old state $x$.
The enlarged diagram is the punctured torus model with two successive
bigons, together with the stabilizations. Mark the bigons separately.
The unique bigon next to $c$ points into $xc$ since $x\mapsto xc$
is the contact chain map and the old differential vanishes.

If the monopole differential were transposed, its coefficient out
of $xc$ for the single variable of this bigon would be one. The
chain equation of the reduced middle operation would give zero for
this coefficient by Lemma~\ref{lem:constant}. Indeed, both constant
differentials vanish, so positive terms of the operation cannot
contribute at first order. This contradiction fixes the direction.
\end{proof}

\subsection{Eliminating the remaining terms}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
For the fixed data at $X$ use the identification of the weighted
differential just proved and set, in the diagram $J$,
\[
                 \phi_X=Q_D\,H_*(I_D(1)).
\]
This is an isomorphism by Lemma~\ref{lem:eliminate} and
Proposition~\ref{prop:cap}. The empty list uses the closure
identification. If the state set is empty both groups vanish, and
the unique map suffices.

For each edge reduce \eqref{eq:incidence} as above. In the constant
bases the differential at the common end is the actual weighted
differential of the adapted diagram by
Corollary~\ref{cor:coordinates}. It has cyclic degree one on the
lift by the homogeneous monopole contraction. In particular every
empty move raises degree by one for its own vector. Distinct domains
with the same endpoints have distinct vectors by
Lemma~\ref{lem:domains}.

Suppose first that the reduced composite $(A')^{-1}FA$ has a term
$x\to z$ of nonzero exponent $u$ for the compression. Subtract the
constant term $x\to xc$. The label relation gives a domain
$xc\to z$ of vector $u$ on the nice compressed diagram. The lifts
$(xc,w)$ and $(z,w+u)$ have equal degree. For a turned term
$z\to y$ compare with $yc\to y$ at the \emph{same output lift}
$w+u$. This time the domain runs from $z$ to $yc$, of vector $u$,
and the equal degrees occur at $(z,w)$ and $(yc,w+u)$. For a
diffeomorphism use the transported state in place of $xc$.

In all cases the domain is nonzero and nonnegative by full marking.
Its factorization into empty moves in Section~\ref{sec:transfer}
has length strictly between zero and $L$, since a repeated state
would give a nonzero nonnegative periodic domain. Its total degree
cannot be zero modulo $L$. Thus only the constant term remains.

At one the extra contraction and its inverse cancel on homology,
and Corollary~\ref{cor:coordinates} identifies the Heegaard map
in the original coordinates. Equation~\eqref{eq:atone} identifies
the monopole map with the prescribed geometric one. Hence the
claimed square uses precisely the two maps $\phi_X,\phi_Y$ fixed
before selecting this edge. Proposition~\ref{prop:genus} transports
all the squares to the reference groups.
\end{proof}
\section{From compressions to arbitrary cobordisms}\label{sec:handles}

For each nonempty connected-boundary object in a small skeleton
take the finite discrete space of isomorphisms from $H(X)$ to $M(X)$.
Proposition~\ref{prop:finite} applied to a single vertex shows that
each space is nonempty. Each equation for an identification, a
compression or its turn cuts out a closed subset of the product of
these spaces. The same proposition gives the finite intersection
property. Compactness therefore supplies a family $\Phi_X$ satisfying
all these equations. Extend it by parametrization. The equations for
automorphisms give independence of the parametrization. From here on
we keep this family fixed.

\subsection{Product bands}

A contact one-handle $b$ induces an isomorphism in either theory.
On a Heegaard diagram it adds a band with no new attaching circles,
and both sides of the band meet the exterior, where multiplicity
vanishes. On closures it is a common-closure identity. We will use
cancellation and disjointness in the form of
\cite[\S3, especially Lemmas 3.12--3.15]{JZ} and
\cite[Lemma 3.12 and \S4]{Li} with Section~\ref{sec:binary}.

\begin{lemma}\label{lem:bands}
There is a unique extension of the family to nonempty objects
commuting with product bands. It commutes with identifications and
compressions, including their turns.
\end{lemma}
\begin{proof}
First suppose the boundary is connected and the feet of $b$ face
a common component of one signed region. Join the feet by an arc
in that component and close it through the band across the two
new dividing strands. The resulting contact two-handle cancels $b$,
with the cancellation identification of the end. Both intermediate
and final boundaries are connected. The comparison squares for
the compression and the identification imply the square for $b$,
since the compression in this pair is invertible.

For arbitrary feet, make a graph with a vertex for each positive
or negative region and an edge for each suture between its two
regions. The graph is connected. Hence on the positive vertices
the graph joining any two with a common negative neighbor is also
connected. Choose a spanning tree of the latter graph. Along each
tree edge add a band with feet on the two sutures facing the chosen
negative neighbor. Choose all feet disjointly and off $b$. Each
of these bands has a common negative region available, even if $b$
has already been added, since a band can join or enlarge regions
of either sign but cannot split them. After adding the tree bands
there is just one positive region. Thus the square for $b$ holds
there. Commuting the two orders and cancelling the auxiliary
isomorphisms gives the original square.

For nonempty $X$ choose disjoint bands $b$ joining all boundary
components, and write $X_b$ for the result. Necessarily
\begin{equation}\label{eq:extend}
                  \Phi_X=M(b)^{-1}\Phi_{X_b}H(b).
\end{equation}
Two systems can be made disjoint by shrinking and moving feet along
sutures, with the induced identifications retained. After either
system the other consists of bands on connected boundary. Compute
\eqref{eq:extend} using their union in the two orders to prove
independence. Transport the bands under a diffeomorphism. For one
more band, a disjoint completing system for the input still completes
the output. Its commutation with that band proves the required square.

For a compression choose one system off the attaching annulus
which completes both ends. Each boundary component after compression
has an old suture interval outside that annulus. Indeed the new
dividing arcs on the cap disks pair old ends and contain no closed
component in the disks. Take old intervals representing all pieces
before and after compression and join them to a common interval
with separate feet. The bands commute with the compression in
either direction. Apply the connected-boundary square and invert
the band maps.
\end{proof}

Take $\Phi_{\varnothing}$ to be the unique isomorphism of the two
lines. On a nonempty object follow ball addition by a band to the
old boundary. The zero--one cancellation identifies the composite
with the original object. Inverting the band proves comparison for
ball addition. From the empty end both maps to the ball are nonzero
maps of binary lines. This proves the square for every $C_0$ and
for the inverse isomorphisms used in \eqref{eq:balls}.

Interior handles commute with completing bands transported by their
boundary identifications. Thus it suffices to prove their equations
when the boundary is connected. In particular a join or a split of
components becomes an addition or removal on a connected end.
We have used no decomposition of a monopole group as a tensor
product over the components of $X$.

\subsection{A framed knot and a disk on the boundary}

\begin{lemma}\label{lem:knot}
The family commutes with every interior two-handle map.
\end{lemma}
\begin{proof}
Let $K$ be the framed attaching knot. Join its solid torus
neighborhood to a small disk $D$ crossing one suture by a thin tube
along an embedded arc. The enlarged solid torus $V$ meets the
boundary exactly in $D$ and still has core $K$. Its exterior $E$
has connected boundary, obtained by replacing $D$ by a punctured
torus. Denote the meridian and framed longitude of $V$ by $m,\ell$.
We claim that, with suitable dividing curves on this punctured torus,
the required trace factors as
\begin{equation}\label{eq:knot}
                  X\xrightarrow{C_m^\vee}E
                   \xrightarrow{C_\ell}X_K .
\end{equation}

To prescribe the contact data take a cancelling contact one--two
pair in the invariant product of a sphere divided by one circle.
Choose the attaching arc in a single signed region, closing it over
the band across both new strands. The belt and attaching curves
on the intermediate torus meet once and each meets the dividing
set twice. Reserve a small disk across the equator away from this
construction. Delete its product and insert the remaining picture
in the vertical product at $D$, matching the invariant germs along
the seam. Send the two intersecting loops in order to $m,\ell$
in the vertical orientation, opposite to that on $\partial E$.
The loops form bases up to signs. A map on their regular neighborhoods
extends over the remaining annular collar with the prescribed seam
identification. Carry the dividing curves along by this map.

Compression along $m$ restores $V$, and compression along $\ell$
restores the surgered filling. In \eqref{eq:knot} the first operation
is the turn of the meridian compression on the oppositely oriented
pair. On the vertical boundary it supplies the one-handle of the
cancelling pair, so that boundary is the invariant product relative
to the seam. In the four-manifold glue the compression products
along the common exterior. After rounding their common collar the
added piece is $D^2\times I\times I$ attached along
$\partial D^2\times I\times I$ about $\ell$ with its torus parallel.
In the meridional filling this is exactly the framed core. Indeed
a meridional twist carrying $\ell$ to a product longitude extends
over $V$ and carries its parallel with it. This verifies the trace,
including the framing. Use the two induced end identifications in
\eqref{eq:knot}. Both squares now follow from
Lemma~\ref{lem:bands} and the turn convention of
\cite[\S6]{JZ} and \cite[\S5.2]{Li}. Composition gives the desired
equation, also for an ordered framed link.
\end{proof}

\subsection{Two stabilizations}

A single cancelling two-handle gives only a left inverse to the
one-handle map. Two one-handles have enough symmetries to restrict
the ambiguity to a summand killed by the first cancellation.

\begin{lemma}\label{lem:stabilization}
The family commutes with interior one- and three-handle maps.
\end{lemma}
\begin{proof}
Move the feet into a ball in the connected input, retaining all
induced identifications. Attach two interior one-handles, obtaining
$X_1,X_2$. Let $I:X\to X_1$ be the first attachment and $U:X\to X_2$
the double attachment. Let $P_2,P_1$ be the successive cancelling
two-handles along the cores closed through the ball, so that
$P_2U=I$ and $P_1P_2U=\mathrm{id}_X$. Write $e_i$ for the two
core classes. Both the interchange of the handles and the slide
$e_2\mapsto e_2+e_1$, $e_1\mapsto e_1$ extend over $U$ relative to
its input. For the slide, push one parametrized foot of the second
handle once through the first, returning the foot with its original
framing. The isotopy on $X_1$ extends on a collar, and the closing
arc changes by the track of the foot. Thus both diffeomorphisms
fix the image of either double attachment pointwise.

Write $u=H(U)$, $p_i=H(P_i)$ and let $a_i$ be the homological action
of $e_i$ on the local Heegaard factor. We need
\begin{align}
 H(X_2)&=uH(X)\oplus a_1uH(X)\oplus a_2uH(X)
                     \oplus a_1a_2uH(X),\label{eq:four}\\
 p_2a_2&=0.\label{eq:kill}
\end{align}
To identify the local factor, realize the ball as a standard sutured
ball joined to $X$ by a product band and use zero--one cancellation.
Make the attachments in this ball away from the band. Before the
band is attached the Heegaard diagrams are disjoint, and adding it
is an isomorphism. The symmetries and cancellations in question are
supported on the punctured factor.

Cap its equatorial boundary by a pointed disk. Disks and triangles
of multiplicity zero there are the sutured counts, by positivity
and split data near the point. In the split diagrams of
\cite[Definition 7.5]{Juhasz} each new torus has two generators.
The two bigons from upper to lower cancel, and a transverse core
loop meets the first-family edge of just one. Hence $u$ adds both
upper generators, and $a_i$ changes upper to lower in factor $i$
and kills lower. This gives \eqref{eq:four}, with each parametrization
injective. The actions commute and square to zero.

For covariance of these actions use the weighted disk and triangle
identities of \cite[Lemmas 3.1 and 3.5, Proposition 3.2 and
Theorem 3.6]{HN} on this pointed factor. Transport the loop under
the diffeomorphism. For a change of second family the triangle
identity with the top generator commutes with the first-family
weight. For a change of first family use the other boundary, which
has the same intersection modulo two because the whole boundary
pairs trivially with the loop. Continuation preserves the weight by
additivity and we may stabilize away from the loop. For $P_2$ use
a parallel of the surgery longitude. This represents $e_2$ before
surgery and bounds a meridian disk afterwards. The common-curve
triangle identity gives \eqref{eq:kill}.

The swap interchanges the two single translates in
\eqref{eq:four}, and the slide adds the first to the second.
Consequently their common fixed space on that pair is zero. Both
preserve the double translate. The diffeomorphism equations already
proved imply
\[
 v=\Phi_{X_2}^{-1}M(U)\Phi_X=uT+a_1a_2uB
\]
for endomorphisms $T,B$ of $H(X)$. By Lemma~\ref{lem:knot},
$p_1p_2v=1$. Equations \eqref{eq:kill} and $p_1p_2u=1$ now give
$T=1$, and applying only $p_2$ gives
\[
               \Phi_{X_1}^{-1}M(I)\Phi_X=p_2v=p_2u=H(I).
\]

For an interior three-handle turn the trace around and apply this
argument to the duals of the two functors on turned arrows, with
comparison $(\Phi_X^{-1})^*$. Turned two-handles are two-handles.
On the Heegaard side \cite[Theorems 1.3 and 6.6]{JZ} identifies the
dual operation with the Heegaard operation in the reversed
presentation. On the monopole side only the transposed symmetry
and cancellation equations were used. Transposing back proves the
claim without imposing a pairing condition on $\Phi$. Completing
bands handle joins and splits as above.
\end{proof}

\subsection{The full cobordism map}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A contact three-handle is the interior three-handle on the parallel
sphere followed by the inverse of ball addition. This is the
description in \cite[\S6]{JZ} and \cite[\S3]{Li}. All its factors
have comparison squares. By contact cell decomposition we now have
the square for every gluing map, including changes of surface and
dividing set \cite[Theorem 5.8 and Proposition 6.5]{JZ}.

For $\mathcal W:X\to Y$ use the same balls as in
Section~\ref{sec:balls}. Every component with boundary in the
special trace meets both ends, since its vertical boundary is a
product and the ends have no closed components. Order the handles
with no relative minima or maxima. A closed three-dimensional
component cannot first appear in an index-one or index-two step.
If it appeared at a separating three-handle, it could never rejoin
a component with boundary before the output. Hence all cuts are
allowed. Lemmas~\ref{lem:knot} and~\ref{lem:stabilization} give
the special square. Using \cite[Definition 10.1]{Juhasz} and
\eqref{eq:balls} gives
\[
 \begin{aligned}
 M(\mathcal W)\Phi_X
   &=M(j)^{-1}M(S)M(G)\Phi_X\\
   &=M(j)^{-1}\Phi_{Y'}H(S)H(G)\\
   &=\Phi_Y H(j)^{-1}H(S)H(G)=\Phi_YH(\mathcal W).
 \end{aligned}
\]
The same $\Phi_N$ was used after gluing and before the special
trace. A spectator ball gives the identical calculation at empty
ends. Both functors are defined independently of the decomposition,
so all presentations give this equation.
\end{proof}

\begin{remark}\label{rem:closed}
A wholly closed four-dimensional component $C$ is different from
a closed component of the vertical contact boundary. The latter
was covered by \eqref{eq:balls}. If one allows the former in
\cite[Definition 2.4]{Juhasz}, the handle description in
\cite[\S8]{Juhasz} gives no value for it. No gluing across a
nonempty balanced component can create such a component, since a
collar of the boundary of the seam remains vertical. Thus any common
multiplicative scalar convention extends the comparison. Equality
of the two scalars is necessary already on the empty object.

One geometric convention removes a small coordinate four-ball
from $C$ and gives the resulting vertical sphere its standard
positive tight structure. Moving the center, shrinking the chart
and moving the oriented frame show independence up to isotopy.
After assigning a standard ball of that sphere to the outgoing
end, the map is computed on a ball by the product trace with an
interior connected sum by $C$. Its scalar agrees in the two
theories by the theorem. On the Heegaard side disjoint union
multiplies by this scalar. For the monopole calculation merge the
closure with $R\times S^1$ by untwisted excision
\cite[Theorem 3.1]{KMexc}. The sections are nonseparating in their
respective components and the second factor is the ball line.
Move the connected sum ball through the merge off the section
tracks. Taking the sum on the ball factor before merging or on
the output afterwards gives the same trace. The extremal
projections agree by the section products. Inverting the merge
proves the same scalar formula.
\end{remark}

\begin{corollary}
Let $B_i:X_i\to X_{i+1}$ be a bypass triple and let
$K_i:X_i\to X'_i$ be the same framed surgery off the bypass
region, with $B'_i$ the surgered bypasses and indices modulo three.
The two bypass triangles and all three surgery maps are intertwined
by the same family of isomorphisms.
\end{corollary}
\begin{proof}
Each bypass is a product band followed by a compression. The
individual squares and disjointness give
\[
\begin{aligned}
 M(K_{i+1})M(B_i)\Phi_{X_i}
 &=\Phi_{X'_{i+1}}H(K_{i+1})H(B_i)\\
 &=\Phi_{X'_{i+1}}H(B'_i)H(K_i)
   =M(B'_i)M(K_i)\Phi_{X_i}.
\end{aligned}
\]
The individual squares also hold when an edge map vanishes.
\end{proof}

\end{document}